\documentclass[envcountsect,envcountsame]{llncs}
\usepackage{amsmath,amssymb,booktabs,graphicx}
\usepackage{microtype}
\usepackage{xurl}
\usepackage{tikz}
\usetikzlibrary{plotmarks}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Garbled RAM with One Copy of the Initial Memory},
  pdfauthor={}
}

\newcommand{\TV}{\mathop{\mathrm{TV}}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\eps}{\varepsilon}
\newcommand{\negl}{\mathop{\mathrm{negl}}}
\newcommand{\bin}{\mathop{\mathrm{bin}}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\poly}{\mathop{\mathrm{poly}}}
\newcommand{\xor}{\mathbin{\oplus}}
\newcommand{\tO}{\widetilde{O}}

\newcommand{\Sim}{\mathsf{Sim}}
\newcommand{\bits}{\{0,1\}}
\newcommand{\pair}[1]{\langle #1\rangle}

\newcommand{\Fgram}{\mathcal{F}_{\mathsf{GRAM}}}
\newcommand{\Flay}{\mathcal{F}_{\mathsf{Lay}}}
\newcommand{\Fpriv}{\mathcal{F}_{\mathsf{Priv}}}
\newcommand{\From}{\mathcal{F}_{\mathsf{ROM}}}
\newcommand{\Simlay}{\Sim_{\mathsf{Lay}}}
\newcommand{\Simfix}{\Sim_{\mathsf{fix}}}
\newcommand{\Real}{\mathsf{Real}}
\newcommand{\Ideal}{\mathsf{Ideal}}
\newcommand{\Inj}{\mathsf{Inj}}
\newcommand{\Lay}{\mathcal{L}}
\newcommand{\Bad}{\mathsf{Bad}}
\newcommand{\Cost}{\mathsf{Comm}}

\begin{document}
\pagestyle{plain}
\title{Garbled RAM with One Copy\texorpdfstring{\\}{ }of the Initial Memory}
\author{
Tianpei Lu$^{1}$ \quad Bingsheng Zhang$^{1}$ \quad Shoumeng Yan$^{2}$ \quad Cong Wang$^{3}$ \quad Kui Ren$^{1}$\\[6pt]
\normalsize $^{1}$The State Key Laboratory of Blockchain and Data Security, Zhejiang University. \\
\normalsize $^{2}$Ant Group, \normalsize $^{3}$City University of Hong Kong\\[4pt]
\small \texttt{\{lutianpei, bingsheng, kuiren\}@zju.edu.cn}, \quad  \texttt{Shoumeng.ysm@antgroup.com}, \quad \texttt{congwang@cityu.edu.hk}
}
\institute{}
\maketitle
\thispagestyle{plain}

\begin{abstract}
We construct a single-execution garbled RAM that transmits only one masked copy of a private $M$-bit database, achieving $M+\tO(T\lambda)$ bits of total communication for $T$ steps at a fixed logarithmic word size under one-way functions. Write-based initialization of access-only schemes requires $\Omega(M\lambda\log^2 m)$ bits even with recent constructions~[CRYPTO~23, CRYPTO~25, CCS~26], while Goyal, Saha, and Yang~[ePrint~26] reduce this to $2M+\tO(T\lambda)$ (or $\frac{4}{3}M+\tO(T\lambda)$ by exact summation) using recursive position maps and leave coefficient one open.

Our compiler reduces single-execution garbled RAM to a read-once array functionality that returns words privately to the CPU while exposing fresh random physical positions to the evaluator. Using the connected memory primitives of~[ePrint~26], we first simulate the entire garbled computation at the actual feasible route and then replace the joint distribution of the public layout description and observed positions, paying the statistical layout error once. We realize this functionality with a reversible permutation on a tightly padded rectangle whose coordinate shifts are sums of two private table lookups, reducing shift uniformity to bipartite-graph connectivity. Combining this layout with fixed-set masking covers and a bucketed cache sharpens the additive overhead to $O(T\lambda L^3(\log(L+1))^{3/2})$, where $L=\ceil{\log(m+T)}$ and $m$ is the number of words.

Complementing the upper bound, we establish a multiscale read lower bound for arbitrary single-execution garbled RAMs with unrestricted evaluation order. For an explicit one-word-output program, every fixed database incurs $\Omega(T\log T)$ expected word reads on uniform inputs whenever $M/(r+w)\ge T^{1+\xi}$ for a constant $\xi>0$, where $w$ is the word size and $r$ measures space redundancy including the short input-encoding state.
\renewcommand{\textperiodcentered}{\ensuremath{\cdot}}
\end{abstract}

\section{Introduction}\label{sec:intro}

Consider a database of records in which each record contains a pointer to another record. A client supplies a starting address, traverses $T$ records by following pointers, and learns a single bit of the final record. The database owner wishes to send a one-shot garbling of this computation while hiding both the database contents and the access trace: even noticing that the third read revisits the first location leaks the presence of a cycle, regardless of the output bit.

Garbled RAM~\cite{LO,GLO} enables such oblivious pointer chasing without interaction. When the initial database is itself private and much larger than the computation, two dual questions govern the cost of one-shot garbling. First, for an $M$-bit database, can the garbler transmit a single masked copy of the memory while charging all remaining cryptographic overhead exclusively to the $T$ execution steps? Second, once the garbled object approaches this $M$-bit communication floor, how many physical memory reads must an arbitrary private evaluator perform?

An elementary counting argument shows that one copy is a natural communication floor. Take the program that simply returns the word at its input address. The garbler prepares the garbled object before learning which address will be queried. Given both the garbled object and the secret input-encoding state, an unbounded decoder could run the evaluator independently on every address and reconstruct the entire database. Since the real evaluator receives only the encoding of one address, whenever the encoding state is short, almost all $M$ bits must reside in the transmitted object. The deeper questions are whether hiding the access pattern forces a second database-sized data structure in communication, and whether achieving low space redundancy forces superlinear read complexity during evaluation.

\subsection{Cost of Storing a Permutation}

Goyal, Saha, and Yang (GSY)~\cite{GSY} demonstrated how to avoid attaching a $\lambda$-bit cryptographic label to every bit of the initial database. Their protocol stores a masked array in a secret permuted order. On each step, the evaluator learns a physical location in this array and receives labels for the stored word while its contents remain hidden; a small private cache handles every address after its first access.

Number the $m$ real addresses from $0$ to $m-1$. Suppose the first three logical reads are $a,b,a$ with $a\ne b$. On a repeated address at step $i$, the cache answers the read and the physical array receives the unused dummy name $m+i$:
\[
\begin{array}{c|ccc}
 &0&1&2\\ \hline
\text{logical address}& a& b& a\\
\text{name sent to the permutation}& a& b& m+2\\
\text{physical position}& \pi(a)&\pi(b)&\pi(m+2).
\end{array}
\]
For a uniform secret permutation $\pi$, the bottom row follows the exact same distribution as three distinct real addresses. The same discipline accommodates writes, provided the cache always retains the latest logical word.

The bottleneck is that the garbled program must evaluate $\pi$ on hidden names, since storing $\pi$ in the clear would reveal the mapping. GSY store $\pi$ in a smaller private memory and recurse, obtaining $2M+\tO(T\lambda)$ communication under one-way functions for security parameter $\lambda$. In fact, their four-images-per-word recursion already achieves a tighter constant: ignoring dummy padding and rounding, the recursive table sizes form the geometric series $M,M/4,M/16,\ldots$, yielding a leading term of $\frac{4}{3}M$. Widening the word size brings the leading coefficient closer to one, and GSY explicitly ask whether coefficient one is attainable while keeping the word-size constant fixed~\cite[Sec.~7]{GSY}.

\begin{theorem}[Communication upper bound, informal]\label{thm:intro}
Assume one-way functions and the connected memory interfaces of GSY~\cite{GSY}. For a single execution on $m$ private words of $w=\Theta(\log M)$ bits each, $M=mw$, the total communication is
\[
 M+\tO(T\lambda),
\]
counting the garbled program, initial memory, selected input labels, and output decoder, while hiding the logical access pattern. With fixed-set masking covers and a bucketed cache, the additive term sharpens to $O(T\lambda L^3(\log(L+1))^{3/2})$, where $L=\ceil{\log(m+T)}$.
\end{theorem}

We adopt the parameter conventions of GSY: $\lambda\le T\le m\le\poly(\lambda)$, $w\ge 4\ceil{\log(2M)}$, and $O(w)$-bit input and output, with the input fixed independently of the garbling coins. The leading coefficient governs total communication whenever $M$ dominates the additive term; for example, setting $T=\lambda$ and $m=\lambda^3$ yields $(1+o(1))M$ total communication. Corollary~\ref{cor:main} gives the formal communication bound, and Theorem~\ref{thm:sharp} establishes the sharpened additive overhead.

On the lower-bound side, we prove that compressing the garbled representation close to one copy of $M$ carries an unavoidable read-complexity penalty for \emph{any} single-execution garbled RAM, independent of whether it uses a static permutation, an explicit position map, or any offline preprocessing.

\begin{theorem}[Multiscale read tails, informal]\label{thm:intro-tail}
There exists an explicit $T$-step program on $O(w)$ input bits returning one $w$-bit word such that for any correct single-execution garbled RAM with physical cell width $\Theta(w)$ and encoding state $|e|\le(1-\gamma)M$, letting $r=|F|+|e|+|d|-M$ and $R=M/(r+w)$: whenever $R\ge T^{1+\xi}$ for a constant $\xi>0$, every fixed database incurs $\Omega(T\log T)$ expected distinct initial-cell reads on uniform inputs, and any worst-case read cap exceeded with negligible probability must satisfy $\Omega(R)$.
\end{theorem}

Theorem~\ref{thm:multi} in Section~\ref{sec:multi} gives the full continuous tradeoff across all redundancy regimes $R\ge k$, $1\le R<k$, and $R<1$. Comparing access-only bounds against private-memory garbling requires accounting for database initialization: writing $2^{30}$ words before running $4096$ steps adds $262{,}144$ writes per logical step. Table~\ref{tab:prior} places this write-based loading strategy~\cite[Table~1]{GSY} alongside direct masked-array protocols; Section~\ref{sec:comparison} derives each entry.

\begin{table}[tbp]
\caption{Communication upper bounds in bits for $m$ private words followed by $T\le m$ steps, where $M=mw$, $w=\Theta(\ell)$, and $\ell=\log m$. The upper group substitutes $m+T$ instructions into published access bounds, reflecting write-based loading without claiming optimality. The lower group transmits masked arrays directly; both GSY rows analyze the same construction.}
\label{tab:prior}
\centering
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Construction & Venue & Assumption & With private memory\\
\midrule
EpiGRAM~\cite{Epi,Nano} & EUROCRYPT 22 & CCRH & $O(M\lambda\ell^3)$\\
NanoGRAM~\cite[Thm.~1.1]{Nano} & EUROCRYPT 23 & CCRH & $O(M\lambda\ell^2\poly(\log\ell))$\\
Tri-state~\cite{HKO,merge} & CRYPTO 23 & OWF & $O(M\lambda\ell^2\log\ell)$\\
PicoGRAM~\cite[Thm.~1.1]{Pico} & CRYPTO 25 & DDH & $O(M\lambda\ell^2)$\\
Garbled Merge~\cite[Table~1]{merge} & CCS 26 & CCRH & $O(M\lambda\ell^2)\cdot\omega(1)$\\
\midrule
Concise GRAM~\cite[Thm.~7]{GSY} & ePrint 26 & OWF & $2M+\tO(T\lambda)$\\
Exact sum of~\cite[Eq.~(10)]{GSY} & ePrint 26 & OWF & $\frac{4}{3}M+\tO(T\lambda)$\\
This work, Cor.~\ref{cor:main} & --- & OWF via~\cite{GSY} & $M+\tO(T\lambda)$\\
\bottomrule
\end{tabular*}
\end{table}

Losslessly compressing a uniform permutation cannot reach coefficient one: representing an arbitrary permutation on $[m]$ requires $\log(m!)=m\log m-O(m)$ bits, which is a constant fraction of $M$ at fixed logarithmic word size. To beat this barrier, we exploit the fact that the evaluator observes only $T$ images of the permutation rather than its full table.

\subsection{Read-Once Layout Interface}

The cache discipline above isolates an intermediate read-once functionality $\Flay$: initialized on a private array $U$, on each distinct query $z_i$ it returns $U[z_i]$ privately to the calling circuit while revealing only the next position $V_i$ of a uniformly random ordering of $[n]$ to the evaluator. In the $a,b,a$ example, the third query fetches a dummy word whose exposed physical position is distributed identically to the third position of three distinct accesses.

Although pointer chasing is data-dependent, fixing $(P,D,x)$ determines every logical reply and hence the entire sequence of requests before any layout coins are sampled, so the cache induces a single fixed tuple $z$ of distinct names. This separation relies on the split output interface of $\Flay$: the CPU branches only on logical replies, whereas the physical routing positions are visible solely to the evaluator.

\paragraph{Two simulation layers.}
Write $J$ for the public description of a permutation $\pi$ and $\sigma$ for its private state. Simulating the evaluator's public routing view requires, for every fixed distinct $z$,
\[
 (J,\pi(z))\ \approx_{\mathrm{stat}}\ (J,V),
\]
where $V$ is uniform without replacement and independent of $J$; matching the marginal distribution of $\pi(z)$ alone would permit publishing $\pi$ in the clear and inverting every queried name.

The garbled memory introduces a second coupling, since the masked array satisfies $A[\pi(a)]=U[a]$ and shares the same permutation with the observed route. We therefore simulate the entire garbled computation at the real feasible route given $J$ and the output, and only afterward invoke the layout simulator to replace the route by $V$. Theorem~\ref{thm:reduce} composes these two steps while charging the statistical layout error once, leaving a simulator that receives only $(1^\lambda,P,y)$. Beyond statistical privacy, a viable realization must evaluate each image in $\poly(\log m)$ gates and private probes while avoiding power-of-two domain rounding that would inflate padding to a constant fraction of $M$.

\subsection{Two-Table Permutations}

To achieve both a short private description and a polylogarithmic evaluation circuit over a tightly padded domain, we arrange positions in a rectangle of width $A$ (a power of two near $T\sqrt{\lambda}$) and height $b=\ceil{(m+T)/A}$. In the sparse regime $m+T\ge T\lambda$, the height satisfies $b=\Omega(\sqrt{\lambda})$ while the final partial row wastes fewer than $A$ words, keeping padding inside the additive term. In the complementary dense regime $m+T<T\lambda$, the extra copy in GSY already fits inside $\tO(T\lambda)$.

Represent each position as a binary column $X\in\F_2^a$ and a row $Y\in\mathbb{Z}_b$, splitting $X$ into a constant number of short chunks. Each mixing block first scrambles $X$ by a public invertible affine transformation, then updates $Y$ and each chunk in turn. When updating a coordinate $u$, we treat all remaining coordinates $v$ as an index and apply
\[
 u \gets u + S(v),
\]
using addition modulo $b$ for $Y$ and bitwise XOR for binary chunks. Every choice of $S$ yields a bijection regardless of whether $b$ is composite, since $v$ is left unchanged.

A straightforward way to realize $S$ hashes $v$ into $e=O(\log T)$ independent private tables of size at least $2T$ and sums the retrieved entries. For a fixed list of fewer than $T$ prior queries and a distinct target, each table avoids collision with probability at least $1/2$, so $O(\log T)$ tables isolate the target in at least one fresh cell with high probability. Repeating this block suffices for Corollary~\ref{cor:main}, yet both the private description and the hidden probe count pay a logarithmic factor for the $e$ tables.

\paragraph{Two tables suffice.}
Using just two independent public hashes $H_0,H_1$ and setting
\[
 S(v) = F_0[H_0(v)] + F_1[H_1(v)],
\]
the target may hit occupied cells in both tables with constant probability. Even then, the sum can remain uniform. Suppose prior queries revealed $L_0+R_1$ and $L_1+R_0$, and the target queries $L_0+R_0$. Although both cells appeared previously, adding any shift $t$ to $L_0$ and subtracting $t$ from $R_1$ preserves both prior sums while shifting the target sum by $t$. Only when a third prior query $L_1+R_1$ closes the cycle does this freedom vanish.

Following the bipartite-graph perspective of Pagh and Pagh~\cite{PP}, view each table cell as a vertex and each prior query as an edge between its two cells. Conditioned on the prior edge sums, the target shift is uniform if and only if its endpoints lie in different connected components. Cycles elsewhere in the graph are harmless, and the evaluator never observes this graph.

\subsection{Tuple Coupling Analysis}

To lift single-shift uniformity to a tuple mixing bound, we couple two executions whose input lists agree on $q$ common names and differ on one target name, sharing all public coins. At each update stage, we sample the shifts of the common points first. Whenever both targets retain uniform shifts, we couple them to the same uniform updated coordinate; a single unobstructed block coalesces their entire positions.

Coupling can fail in two ways. First, a target's complementary coordinates may collide with those of a common point. At the row update, the initial triangular scramble bounds this probability by $2q/A$; at a chunk of size $s$, the untouched suffix is protected by the scramble while the row and earlier chunks are already refreshed, giving a collision probability of $O(qs/(Ab))$. Keeping $s\le\sqrt{b}$ makes this term small. To avoid conditioning bias across stages, we pre-sample ideal fresh coordinates for the entire block and bound the first blockage.

Second, distinct complements may hash to connected endpoints in the common graph. With $B\ge 2T$ cells per table, a shortest path of odd length $2i-1$ imposes $i$ equality constraints on each side, contributing at most $q^{2i-1}/B^{2i}\le B^{-1}(1/2)^{2i-1}$. Crucially, we do not need full independence to handle long paths: any path longer than an even cutoff $p$ contains a prefix of $p$ edges whose left-side constraints involve the target and the first $p-1$ edges, while its right-side constraints involve the $p$ edges alone. Thus $p$-wise independence on each side suffices, bounding the prefix probability by $(q/B)^p$. Taking $p=2\ceil{\log(2T)}$ bounds the total connection probability by $O(1/T)$ using polylogarithmic BCH-style hash circuits.

Combining both failure modes gives an $O(\lambda^{-1/2})$ blockage probability per block. Passing from a single target to a $T$-tuple via a hybrid over prefix lengths $q=0,\ldots,T-1$ yields statistical distance at most $T\bigl(O(\lambda^{-1/2})\bigr)^R$ after $R$ independent blocks, jointly with the public coins. Setting $R=\ceil{\sqrt{\log(L+1)}}$ makes this error negligible while using $O(TLR)$ private bits and $O(R)$ private probes per image. By contrast, any statistical layout satisfying our fixed-list requirement needs at least $\log((n)_T)=\Omega(TL)$ private bits.

\subsection{Further Results}

Two further results complete the technical picture.

First, to minimize total communication, we retain the low-probe tables and exploit the fixed logical path twice more: public hashing shrinks the cover-free masking key set inside each balanced-ROM leaf from worst-case to fixed-set guarantees, and public $L$-wise independent hashing places the at most $T$ distinct logical addresses into a constant-call bucketed cache. Under the width-sensitive tri-state bound of~\cite{HKO,merge}, this lowers the additive communication term from $O(T\lambda L^5\log L)$ to $O(T\lambda L^3(\log(L+1))^{3/2})$.

Second, Theorem~\ref{thm:multi} in Section~\ref{sec:multi} moves beyond static layouts to arbitrary single-execution garbled RAMs with unrestricted evaluation order and offline preprocessing. Using a conditional-disclosure selector program that outputs one of two supplied words, we erase a random subset of initial bits of $(F,d)$ and branch on both binary values at each missing bit encountered during replay. Privacy rules out the unselected word from the resulting polynomial-size candidate list, and counting across dyadic erasure scales forces a heavy read tail and $\Omega(T\log T)$ expected reads at low redundancy. Appendix~\ref{app:general} complements this with a polynomial-preprocessing single-probe counterexample, a one-bit cell-sampling bound, and a conditional stateful time-cut tradeoff.

\paragraph{Organization.}
Section~\ref{sec:model} specifies the single-execution model and connected memory interfaces, and Section~\ref{sec:reduce} defines $\Flay$ and proves the layout-substitution theorem. Sections~\ref{sec:layout} and~\ref{sec:params} construct the two-table realization of $\Flay$ and instantiate the compiler. Section~\ref{sec:sharp} tightens the cache and ROM overhead under the same layout simulator, Section~\ref{sec:multi} derives multiscale read lower bounds directly from $\Fgram$ privacy, and Section~\ref{sec:comparison} compares prior schemes and states open problems. Appendices~\ref{app:general} and~\ref{app:concrete} collect additional lower bounds and finite-parameter comparisons.

\section{Single-Execution Garbling Model}\label{sec:model}

All logarithms are base two. Write $[n]=\{0,\ldots,n-1\}$ and let $\Inj(n,T)$ be the set of ordered $T$-tuples of distinct elements of $[n]$. A word has $w$ bits, $M=mw$, $\lambda\le T\le m\le\poly(\lambda)$, $w=\Theta(\log M)$, and $w\ge 4\ceil{\log(2M)}$. Set $L=\ceil{\log(m+T)}$; the notation $\tO(\cdot)$ suppresses polylogarithmic factors in $M,T,\lambda$, and public dimensions are part of the program description.

\subsection{Target Functionality}

We adopt the single-execution privacy experiment of GSY~\cite[Def.~2]{GSY}. The public deterministic word-RAM program $P$ has a constant number of registers and an $O(w^2)$-gate step circuit issuing at most one read or write per step (a write returns the written word). Padding idle steps with discarded reads to a fixed address yields exactly one request per step for $T$ steps, with $O(w)$-bit input $x$ and designated output $y$.

\begin{definition}[Single-execution RAM]\label{def:gram}
For public $(1^\lambda,P)$, the ideal functionality $\Fgram^P$ takes private initial memory $D\in(\bits^w)^m$ and private input $x$, executes $P$ on $D$, releases only $y=P^D(x)$ to the evaluator, and terminates.
\end{definition}

A scheme $\Pi=(\mathsf{Gb},\mathsf{En},\mathsf{Ev},\mathsf{De})$ garbles $(1^\lambda,P,D)$ into $(F,e,d)$, encodes $X=\mathsf{En}(e,x)$, and recovers $\hat y=\mathsf{De}(d,\mathsf{Ev}(F,X))$. Total communication is $\Cost=|F|+|X|+|d|$ while the encoder retains $e$, and correctness requires $\Pr[\hat y\ne y]\le\negl(\lambda)$. The real and ideal experiments output
\begin{align*}
 \Real_\Pi(1^\lambda,P,D,x)&=(F,X,d),\\
 \Ideal_{\Fgram,\Sim}(1^\lambda,P,D,x)&=\Sim(1^\lambda,P,y),\qquad y\gets\Fgram^P(D,x).
\end{align*}
We say $\Pi$ \emph{privately realizes} $\Fgram$ if it is correct and a single PPT simulator $\Sim$ makes these distributions computationally indistinguishable for every polynomially bounded family of fixed instances; for a fixed PPT distinguisher $\mathcal D$, write $\mathrm{Adv}_{\Pi,\Sim}$ for its distinguishing advantage, suppressing $\mathcal D$ and the instance. Since the evaluator can replay its entire execution from $(F,X,d)$ and its own coins, any information decoded during routing is part of the view that $\Sim$ must reproduce without seeing $x$, $D$, or the logical trace.

Although the garbler produces $F$ before receiving $x$, the instance $(P,D,x)$ is fixed independently of the garbling and layout coins. We consider a single encoding for a semi-honest evaluator, with input transfer outside the experiment; our functionalities specify this experiment and its internal interfaces without claiming universal composability, adaptive input security, malicious security, or multi-execution reuse.

\subsection{Connected Memory Interfaces}\label{sec:ports}

To isolate the information-theoretic layout analysis from cryptographic wire labels, we first work in a private-wire model where the observer sees only public parameters and explicit releases, while internal replies travel to the calling circuit on private wires and the CPU never inspects routing releases.

\begin{description}
\item[Private memory $\Fpriv$.] Stores $O(S)$ private words behind $S$ fixed ports; each port accepts a private address, operation, and write word, updates the store, and returns the logical reply privately with no public release.
\item[Routed ROM $\From$.] Stores a private array $A\in(\bits^w)^n$; port $i\in[T]$ takes $p_i\in[n]$ on private wires, releases $p_i$ to the observer, and returns $A[p_i]$ privately using the same input.
\end{description}

These ideal interfaces have no capacity failures. Under one-way functions, we instantiate them via connected garbling~\cite{HKO,GSY}: a private memory costs $\tO(Sw\lambda)$ bits including initialization for $\lambda\le S\le\poly(\lambda)$~\cite[Thm.~4]{GSY}, and a balanced routed ROM costs $nw+\tO(T\lambda)$ bits with a per-leaf quota whose overflow probability we analyze separately~\cite[Thm.~8]{GSY}.

All request and reply ports belong to a single garbling with label translations at component boundaries; values depend on earlier replies, while port wiring and label pairs are fixed at garbling time and $X$ is the sole subsequent encoding. Section~\ref{sec:reduce} establishes joint simulation of this connected computation at fixed feasible positions, which an isolated memory simulator with decoded outputs would not imply.

\section{Read-Once Layout Substitution}\label{sec:reduce}

Since only the first access to an address can depend on its initial value while every subsequent access is served by a private cache, the large memory array needs only to answer a sequence of distinct names while exposing physical positions that can be sampled without knowing those names. We formalize this interface as $\Flay$ and compile any statistical realization of $\Flay$ into a single-execution garbled RAM for $\Fgram$.

\subsection{Read-Once Layout Functionality}\label{sec:ideal-layout}

\begin{figure}[htbp]
\centering
\fbox{\begin{minipage}{0.94\linewidth}
\small
\textbf{Functionality $\Flay^{n,T}$} \hfill \textit{Read-once array with public routing}
\par\smallskip
\begin{description}\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\item[Init$(U)$:]
  Store private $U\in(\bits^w)^n$, draw $V\gets\Inj(n,T)$ uniformly and independently of $U$, and set $i\gets 0$.
\item[Read$(z_i)$:]
  On fresh private $z_i\in[n]$ (for $i<T$), leak $V_i$ to the observer, return $U[z_i]$ privately to the caller, and set $i\gets i+1$.
\end{description}
\smallskip
\textit{Admissibility:} The calling program's private inputs fix $z\in\Inj(n,T)$ independently of all layout coins; logical replies may drive subsequent names, while the releases $V$ are visible only to the observer.
\end{minipage}}
\caption{Ideal read-once layout $\Flay^{n,T}$: the observer sees a fresh random position $V_i$ while the caller receives $U[z_i]$ on private wires.}
\label{fig:layout-ideal}
\end{figure}

Figure~\ref{fig:layout-ideal} separates the two recipients: a caller chasing pointers can follow each returned word, yet cannot branch on which physical leaf served it, so fixing the private inputs fixes the queried list $z$ without either the garbler or the simulator knowing $z$ at setup.

\paragraph{Realization on private wires.}
A static layout $\Lay=(\mathsf{Samp},\mathsf{Image})$ over public domain size $n$ samples $(J,\sigma)\gets\mathsf{Samp}$ independently of $U$, where each sample defines a permutation $\pi(a)=\mathsf{Image}(J,\sigma,a)$ of $[n]$. Using $\Fpriv$ and $\From$, protocol $\Pi_{\Lay}$ operates as follows:
\begin{enumerate}
\item Publish $J$, store $\sigma$ in $\Fpriv$, and initialize $\From$ with $A[\pi(a)]=U[a]$ for all $a\in[n]$.
\item On private query $z_i$, evaluate $p_i=\pi(z_i)$ via private probes, submit $p_i$ to the next port of $\From$, and forward the private reply to the caller.
\end{enumerate}
Bijectivity ensures $A[p_i]=U[z_i]$ identically. Given the ideal releases $V$, the layout simulator $\Simlay(V)$ draws a fresh $(J',\sigma')\gets\mathsf{Samp}$, discards $\sigma'$, and outputs $(J',V)$, reproducing the marginal law of $J$ even when $J$ and $\sigma$ are correlated:
\[
\begin{array}{lcc}
\toprule
 &\text{Private replies}&\text{Observer's view}\\
\midrule
\Pi_{\Lay}\text{ with }\Fpriv,\From & U[z] & (J,\pi(z))\\
\Flay\text{ with }\Simlay & U[z] & (J',V)\\
\bottomrule
\end{array}
\]

\begin{definition}[Statistical layout]\label{def:layout}
A static layout $\delta$-realizes $\Flay$ on private wires if every sample defines a bijection on $[n]$ and the observer's view satisfies
\begin{equation}\label{eq:contract}
 \delta_{\Lay}:=\max_{z\in\Inj(n,T)}
 \TV\big((J,\pi(z)),\Simlay(V)\big)\le\delta,
 \qquad V\gets\Inj(n,T)
\end{equation}
under uniform sampling, where $\TV$ denotes half the $\ell_1$ distance and public parameters of $\Simlay$ are suppressed.
\end{definition}

For any fixed $(U,z)$, adjoining the deterministic private reply vector $U[z]$ leaves the total variation distance unchanged, and the quantity maximized in~\eqref{eq:contract} equals $\mathbb E_{j\gets J}\TV(\mathrm{Law}(\pi(z)\mid J=j),\mathrm{Law}(V))$. Placing the maximum over $z$ outside the expectation rules out adaptive queries chosen after seeing $J$, while keeping $J$ in the joint distribution rules out publishing a uniform permutation whose inverse would reveal every queried name.

\subsection{From a Layout to Garbled RAM}\label{sec:compiler}

\begin{theorem}[Layout substitution]\label{thm:reduce}
Assume one-way functions and the connected memory interfaces of Section~\ref{sec:ports}. Let an efficient static layout $\delta$-realize $\Flay$ on $m+T\le n<2(m+T)$ with $(n-m)w=\tO(T\lambda)$, $|J|=\tO(T\lambda)$, private state $\sigma$ of $\tO(T)$ words, and a fixed image schedule of $\poly(L)$ gates and private word probes. Then the compiler $\Pi_{\rm c1}[\Lay]$ below uses $M+\tO(T\lambda)$ bits, and its correctness error and distinguishing advantage satisfy
\begin{align}
 \Pr[\hat y\ne y]&\le\eps_{\rm cor}+\eps_{\rm load}+\delta,\nonumber\\
 \mathrm{Adv}_{\Pi_{\rm c1},\Sim}&\le\eps_{\rm cmp}+\eps_{\rm load}+\delta,
 \label{eq:compiler}
\end{align}
where $\eps_{\rm load}$ is the overflow probability under ideal positions, $\eps_{\rm cor}$ bounds component failures on feasible executions, and $\eps_{\rm cmp}$ bounds the fixed-position simulation loss (including negligible sampling errors). All three terms are negligible, so $\Pi_{\rm c1}[\Lay]$ privately realizes $\Fgram$ whenever $\delta$ is negligible.
\end{theorem}

\paragraph{The caller in the $\Flay$ hybrid.}
Extend $D$ with zero words to $U\in(\bits^w)^n$, initialize $\Flay$ on $U$, and maintain an initially empty private dictionary $\mathcal C$. At step $i$, the CPU issues $(\mathsf{op}_i,a_i,t_i)$ with write value $t_i$; the caller looks up $a_i$ in $\mathcal C$ to obtain a hit bit $f_i$ and word $v_i$ (zero on a miss), makes exactly one call to $\Flay$, and sets
\[
 z_i=\begin{cases}a_i& f_i=0,\\m+i& f_i=1,\end{cases}
 \qquad u_i\gets\Flay.\mathsf{Read}(z_i),\qquad
 r_i=\begin{cases}
 t_i&\mathsf{op}_i=\mathsf{W},\\
 v_i&\mathsf{op}_i=\mathsf{R},\ f_i=1,\\
 u_i&\mathsf{op}_i=\mathsf{R},\ f_i=0,
 \end{cases}
\]
updating $\mathcal C[a_i]\gets r_i$ and returning $r_i$ to the CPU. Writes and padded steps follow the identical schedule, and only the designated output $y$ is released by the CPU.

\begin{lemma}[Caller admissibility]\label{lem:names}
For every fixed $(P,D,x)$, the caller produces a single tuple $z\in\Inj(n,T)$ under every correct layout, and its private-wire execution with $\Flay$ outputs $y=P^D(x)$ with public releases distributed identically to $(V,y)$.
\end{lemma}
\begin{proof}
Inductively, before step $i$ the dictionary $\mathcal C$ stores the latest word for every address visited so far. A miss corresponds to a first visit where $U[a_i]=D[a_i]$ is current, whereas on a hit the dummy reply from $\Flay$ is discarded; storing $r_i$ preserves the invariant on both reads and writes. Every CPU reply therefore agrees with the plain execution, fixing the entire sequence of requests and hit bits independently of the releases. Each real address is queried to $\Flay$ at most once, all dummy names $m+i$ are distinct, and $\Flay$ draws $V$ independently while the CPU releases only $y$.
\qed\end{proof}

\paragraph{Garbling the caller.}
We substitute $\Pi_{\Lay}$ for $\Flay$ and garble the resulting connected computation once; Figure~\ref{fig:whole} depicts one step and Figure~\ref{fig:protocol} specifies the four algorithms. The dictionary $\mathcal C$ is implemented as a binary trie of $O(TL)$ initialized private nodes, each holding a constant number of words (child pointers, payload, and terminal flag). Every lookup traverses all address bits via a reserved dummy node on missing paths, and every update allocates missing nodes from a hidden counter with padded reads and writes at each depth, using $O(L)$ fixed ports per step. The public description $J$ may govern gate wiring efficiently and is charged once, with no secret affecting the port schedule.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,
 block/.style={draw=black!70,rounded corners=1.4pt,align=center,minimum height=.78cm,fill=black!3},
 mem/.style={block,fill=teal!6,draw=teal!60!black},
 wire/.style={->,semithick},every node/.style={font=\small}]
\node[block,minimum width=1.20cm] (cpu) at (0,0) {CPU\\step $i$};
\node[block,minimum width=1.66cm] (cache) at (2.12,0) {Cache\\lookup};
\node[block,minimum width=1.45cm] (choose) at (4.57,0) {Select\\name};
\node[mem,minimum width=1.82cm] (perm) at (6.98,0) {Image\\circuit};
\node[mem,minimum width=1.85cm] (rom) at (9.85,0) {Balanced\\ROM};
\node[block,minimum width=2.05cm] (store) at (6.98,1.36) {Private tables};
\node[block,minimum width=1.9cm,dashed] (observer) at (9.85,1.36) {Evaluator};
\node[block,minimum width=4.05cm] (update) at (6.15,-1.48) {Select reply and update cache};
\node[block,minimum width=1.75cm] (next) at (2.12,-1.48) {Next step};
\draw[wire] (cpu)-- node[above] {$a_i$} (cache);
\draw[wire] (cache)--node[above,font=\footnotesize] {$a_i,f_i$} (choose);
\draw[wire] (choose)--node[above] {$z_i$} (perm);
\draw[wire] (perm)--node[above] {$p_i$} (rom);
\draw[<->,semithick] (store)--(perm);
\draw[wire,dashed] (rom)--node[right] {$p_i$} (observer);
\draw[wire] (rom) |- node[pos=.30,right] {$u_i$} (update);
\draw[wire] (cache.south)-- ++(0,-.34) -| node[pos=.25,above,font=\footnotesize] {$f_i,v_i$} ([xshift=-.6cm]update.north);
\draw[wire] (update)--node[above] {$r_i$} (next);
\node[anchor=west,align=left] at (-.68,1.36) {At setup the garbler places\\$U[a]$ at position $\pi(a)$.};
\end{tikzpicture}
\caption{One step of $\Pi_{\rm c1}[\Lay]$: solid arrows carry wire labels, the dashed arrow marks the decoded routing position, and the operation and write value routed directly to the reply circuit are omitted.}
\label{fig:whole}
\end{figure}

\begin{figure}[htbp]
\centering
\fbox{\begin{minipage}{0.94\linewidth}
\small
\textbf{Protocol $\Pi_{\rm c1}[\Lay]$} \hfill \textit{Single-execution garbled RAM from a static layout $\Lay=(\mathsf{Samp},\mathsf{Image})$}
\par\smallskip
\begin{description}\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\item[$\mathsf{Gb}(1^\lambda,P,D)$:]
  $(J,\sigma)\gets\mathsf{Samp}(1^\lambda,n,T)$; set $U\gets D\|0^{n-m}$ and $A[\pi(a)]\gets U[a]$ for $a\in[n]$.
  Garble a balanced ROM on $A$, private memories for $\sigma$ and an empty dictionary $\mathcal C$, and $T$ connected copies of the step circuit below with fresh coins independent of $(J,\sigma)$.
  Include $J$ and per-step position decoders in $F$; output $(F,e,d)$.
\item[$\mathsf{En}(e,x)$:]
  Select active input wire labels $X$ for $x$.
\item[$\mathsf{Ev}(F,X)$:]
  For $i=0,\ldots,T-1$ on wire labels (aborting on leaf overflow):
  \begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\topsep}{2pt}
  \item $(\mathsf{op}_i,a_i,t_i)\gets\mathsf{CPU}_i$; \quad $(f_i,v_i)\gets\mathcal C.\mathsf{Lookup}(a_i)$; \quad $z_i\gets f_i\cdot(m+i)+(1-f_i)\cdot a_i$.
  \item $p_i\gets\mathsf{Image}(J,\sigma,z_i)$ via private probes; decode $p_i$ for routing and feed its labels to the balanced ROM to obtain $u_i$.
  \item $r_i\gets t_i$ if $\mathsf{op}_i=\mathsf{W}$, else $f_i\cdot v_i+(1-f_i)\cdot u_i$; set $\mathcal C[a_i]\gets r_i$ and pass $r_i$ to $\mathsf{CPU}_{i+1}$.
  \end{enumerate}
  Output the garbled result $Y$.
\item[$\mathsf{De}(d,Y)$:]
  Decode $Y$ with $d$ (propagating abort).
\end{description}
\end{minipage}}
\caption{Compiler $\Pi_{\rm c1}[\Lay]$ with fixed ports and position decoders; cache flags, logical addresses, private probes, and ROM replies remain undecoded.}
\label{fig:protocol}
\end{figure}

\subsection{Fixed-Route Simulation}\label{sec:fixed-route}

Definition~\ref{def:layout} controls only the observer's view in the private-wire computation, whereas in the garbled scheme $A$ and $p$ are correlated: for instance, on $U=(0,1)$ with query $0$ under a uniform permutation, $A[p]=0$ always, while redrawing $p$ independently of $A$ yields $A[p]=0$ with probability $1/2$. We must therefore replace the garbled representation of $A$ before substituting the ideal positions.

Call a route $p$ \emph{feasible} if each leaf receives at most its quota $Q$ of requests. Every subtree with $d$ leaves accommodates $\min(T,dQ)$ requests, so leaf feasibility also guarantees internal routing feasibility.

\begin{lemma}[Fixed-route simulation]\label{lem:lbrom}
Fix $(P,D,x)$ and a layout sample $(j,\sigma)$ before drawing the independent component coins, and suppose $p=\pi(z)$ is feasible with $y=P^D(x)$. There exists a single PPT simulator $\Simfix(1^\lambda,P,y,j,p)$ whose output is indistinguishable from $(F,X,d)$ with advantage at most $\eps_{\rm cmp}$, uniformly over all such fixed instances. Moreover, $\Simfix$ is well defined on every public $j$ in the sampler's support and every feasible route $p$, even when no private state $\sigma$ maps $z$ to $p$.
\end{lemma}
\begin{proof}
Fix the semantic execution from Lemma~\ref{lem:names}, which determines all cache requests, image probes, and ROM offsets independently of the stores' internal randomness. While the reduction relies on this fixed trace, $\Simfix$ receives only $(1^\lambda,P,y,j,p)$. We specialize the connected simulation of GSY~\cite[Sec.~6.2 and Thm.~14]{GSY} to the protocol in Figure~\ref{fig:protocol}.

\paragraph{Routing and leaf slots.}
The public route $p$ fixes every branch, stack transfer, leaf offset, and ordinal within each leaf. Since all bits of a request bundle follow the same transfers, each used leaf port receives a complete address while each unused port receives none. At a leaf starting at physical position $b_\ell$, fold the address-to-offset circuit into its wrapper and pad absent ports locally with $b_\ell$ (offset zero); the resulting $Q$ offsets (with repetitions allowed) are independent of that leaf's mask keys, polynomial, and garbling coins.

Applying the all-slot hybrid of GSY~\cite[Lem.~11]{GSY} to these offsets retains a single simulated masked table per leaf, consistent exposed keys across calls, and fresh slot material. We discard the artificial input encodings and recorded evaluations while keeping the garbled tables, following the projection in GSY~\cite[Lem.~12]{GSY}, so no artificial answer or derived label enters the caller. Routing then delivers genuine answer labels to the right continuations using only $p$, without invoking the uniformity assumption from their load analysis.

\paragraph{One assignment of active labels.}
$\Simfix$ garbles the entire circuit with a single consistent active label on every live ordinary wire, combining the connected private-memory simulator~\cite[Thm.~4]{GSY} for the trie and layout store with the routing and slot simulations above for the ROM, linked by boundary translations. Slot-internal derived labels are generated by the slot simulator with their required correlations; the active input labels form $X$, while the position decoders in $F$ and final decoder $d$ map the corresponding active labels to $p$ and $y$.

Indistinguishability follows by interleaving the gate hybrids in the causal order of the connected execution~\cite[Thm.~14]{GSY}: cache lookup precedes name selection, each image probe depends only on earlier replies, image evaluation precedes routing, the ROM reply precedes the cache update, and the update precedes the next CPU request. Disabled buffers inside routing gadgets are handled once their controls are fixed~\cite[Sec.~7.1 and App.~C]{HKO}, erasing earlier rows carrying an unavailable key as payload before randomizing rows protected by that key. Inside each leaf hybrid, inactive delivery rows and hidden output-adapter terms are removed before replacing the masked table~\cite[Lem.~11]{GSY}, preserving active output labels throughout. The image circuit and its private probes therefore drop cleanly into the same hybrid order in place of the recursive position map and selectors.

The resulting simulated tuple depends solely on the public topology, $j$, the prescribed releases $(p,y)$, and fresh simulation coins; it never checks for a consistent $\sigma$ or inspects hidden wire semantics, which also defines $\Simfix$ on feasible routes outside the real support. Indistinguishability is invoked only on real feasible executions, and summing the polynomially many hybrid losses and conventional memory errors yields $\eps_{\rm cmp}$.
\qed\end{proof}

\subsection{End-to-End Simulation}\label{sec:sim}

\paragraph{Simulator for $\Fgram$.}
On input $(1^\lambda,P,y)$, sample $V\gets\Inj(n,T)$ uniformly and compute $(J',V)\gets\Simlay(V)$. If $V$ is feasible, output $\Simfix(1^\lambda,P,y,J',V)$; otherwise output a dummy tuple of the prescribed public lengths. This simulator uses no memory contents, input, name list, or inverse search; implementing exact uniform draws via a partial Fisher--Yates shuffle with bounded rejection sampling adds only negligible loss to $\eps_{\rm cmp}$.

\begin{proof}[Theorem~\ref{thm:reduce}]
Fix $(P,D,x)$, so Lemma~\ref{lem:names} yields a fixed distinct tuple $z\in\Inj(n,T)$. Write
\[
 R_z=(J,\pi(z)),\qquad I=\Simlay(V)=(J',V),
\]
where $J$ and $J'$ share the same marginal law and Definition~\ref{def:layout} gives $\TV(R_z,I)\le\delta$. Let $\Bad$ denote leaf overflow and set $\eps_{\rm load}=\Pr[\Bad(I)]$.

\paragraph{Correctness.}
Under $I$, a leaf of size $u$ receives at least $Q$ requests with probability at most $\binom{T}{Q}(u/n)^Q\le(eTu/(nQ))^Q$ for $Q\le T$ (and zero otherwise). Partitioning into $\Theta(T/\log T)$ nearly equal leaves with $Q=\ceil{\log T\cdot\omega(1)}$ for a polylogarithmically bounded diverging multiplier yields negligible $\eps_{\rm load}$ by a union bound~\cite[Eq.~(8)]{GSY}. Passing from $I$ to $R_z$ increases the overflow probability by at most $\delta$, and outside overflow and component failures the invariant of Lemma~\ref{lem:names} gives exact correctness.

\paragraph{Privacy.}
Consider three hybrids:
\begin{description}
\item[$H_0$:] Output the real tuple of Figure~\ref{fig:protocol}.
\item[$H_1$:] Sample the real layout and set $p=\pi(z)$. Output $\Simfix(1^\lambda,P,y,J,p)$ when $p$ is feasible, and keep the real tuple on overflow.
\item[$H_2$:] Output the $\Fgram$ simulator above.
\end{description}
Averaging Lemma~\ref{lem:lbrom} over the real layout bounds the transition from $H_0$ to $H_1$ by $\eps_{\rm cmp}$, since both hybrids agree identically on overflow and this step incurs no overflow penalty.

For the transition from $H_1$ to $H_2$, take a maximal coupling of $R_z$ and $I$ and complete each marginal with its own conditional coins. Whenever $R_z=I$ and the ideal route is feasible, feed identical coins to $\Simfix$ in both experiments so their outputs coincide identically. Hence
\begin{equation}\label{eq:coupled}
 \TV(H_1,H_2)\le
 \Pr[R_z\ne I]+\Pr[\Bad(I)]\le\delta+\eps_{\rm load}.
\end{equation}
The coupling is purely an analytical tool applied after the computational hybrid, while the simulator samples $I$ directly. This establishes~\eqref{eq:compiler} without conditioning the layout bound on feasibility or paying $\delta$ twice.

\paragraph{Communication.}
The balanced ROM uses $nw+\tO(T\lambda)$ bits, and the trie and layout stores together hold $\tO(T)$ words with $\tO(T)$ ports (padded to dominate both store sizes and $\lambda$). Since $w=O(L)$, the private memories, ordinary gates, translations, public description, input labels, and decoders together contribute $\tO(T\lambda)$ bits, while physical positions fit in one word because $n<2(m+T)\le 4m$. Adding $(n-m)w=\tO(T\lambda)$ completes the bound.
\qed\end{proof}

\paragraph{Other failure events.}
The proof of~\eqref{eq:coupled} extends verbatim after adjoining independent public coins to both $R_z$ and $I$: for a fixed instance, $\Bad$ may include any event determined by those coins, the route, and the fixed logical trace. Only $H_1$ tests this enlarged event, while the final simulator runs its standard procedure (with arbitrary behavior on failure). Section~\ref{sec:sharp} applies this extension to the bucketed cache and fixed-set masking covers.

\section{Two-Table Layout Realization}\label{sec:layout}

We now instantiate $\Pi_{\Lay}$ from Section~\ref{sec:ideal-layout}, leaving parameter selection and gate accounting to Section~\ref{sec:params}. Reversible coordinate updates guarantee that every realization of the coins defines a bijection on $[n]$ placing each word at its released position, while a two-execution coupling bounds the statistical distance of the joint public view from $\Simlay(V)$.

Fix $A=2^a$, $b=\ceil{(m+T)/A}\ge 2$, $l=\ceil{\log b}$, and $n=Ab$. Represent each element of $[n]$ as $X+AY$ with $X\in\F_2^a$ in binary and $Y\in\mathbb{Z}_b$. Partition $X$ in low-to-high bit order into $d_*$ chunks $X_1,\ldots,X_{d_*}$ of bit-lengths $h_1,\ldots,h_{d_*}$, setting $s_j=2^{h_j}$. This rectangular layout introduces fewer than $A$ dummy positions beyond $m+T$, whereas rounding the full domain to a power of two could add a constant fraction of $M$.

\subsection{Reversible Coordinate Updates}

\paragraph{Block structure.}
The sampler draws public maps and private tables for $R$ independent blocks, and the image algorithm evaluates them sequentially on its private input. Each block first transforms the column by
\[
 X \gets GX \xor H\bin_l(Y),
\]
where $G\in\F_2^{a\times a}$ is a public random unit lower-triangular matrix whose strictly subdiagonal entries are independent uniform bits, and $H\in\F_2^{a\times l}$ is an independent uniform binary matrix. The block then updates $Y$ followed by $X_1,\ldots,X_{d_*}$ sequentially. At a stage updating coordinate $u$, let $v$ be the concatenation of all other current coordinates. Draw two independent public $p$-wise independent hash functions $H_0,H_1$ mapping $v$ into $[B_0]$ and $[B_1]$, where $B_i=2^{c_i}$ and $p=2s$ is even. Sample two private arrays $F_0,F_1$ of lengths $B_0,B_1$ filled with independent uniform elements of the coordinate group, and set
\begin{equation}\label{eq:update}
 u \gets u + F_0[H_0(v)] + F_1[H_1(v)],
\end{equation}
using addition modulo $b$ for $Y$ and bitwise XOR for each binary chunk $X_j$. Fresh public maps and private arrays are drawn for every stage of every block and shared across all addresses: $J$ collects all matrices $(G,H)$ and hash seeds, while $\sigma$ consists of the stage tables. The layout simulator $\Simlay$ samples the public maps from the same distribution without touching the independent private tables and appends the ideal route.

Every coordinate update leaves its complement $v$ intact, so each stage inverts by subtraction in reverse order followed by solving the unit lower-triangular system. Hence every realization of coins defines a bijection on $[n]$. One block consumes $(B_0+B_1)(a+l)$ private bits and performs $2(d_*+1)$ private table reads per address.

\begin{lemma}[Suffix agreement]\label{lem:tri}
For any two distinct inputs to a block, the probability that the scrambled columns $GX\xor H\bin_l(Y)$ agree on their last $v$ bits is at most $2^{-v}$ for all $0\le v\le a$.
\end{lemma}
\begin{proof}
If the inputs differ in $Y$, the uniform matrix $H$ makes their difference uniform over $\F_2^a$. Otherwise $Y$ agrees and $X$ differs. If the first differing bit of $X$ lies before the trailing $v$ positions, its subdiagonal column in the last $v$ rows of $G$ consists of independent uniform bits, making those $v$ output differences uniform. If the inputs differ only inside the trailing $v$ bits, the trailing unit lower-triangular submatrix of $G$ is invertible and preserves a nonzero difference.
\qed\end{proof}

\subsection{Conditional Shift Uniformity}

Represent the cells of $F_0$ and $F_1$ as left and right vertex sets of a bipartite graph, and represent each query $v$ as an edge $(H_0(v),H_1(v))$ labeled with the sum of its two endpoint entries. When coupling two executions that share $q$ common points, we call the multigraph formed by their queries the \emph{common graph}. This graph is purely an analytical object and is never revealed to the evaluator.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,vertex/.style={circle,draw,fill=white,minimum size=5.5mm,inner sep=1pt}]
\foreach \dx/\flag in {0/0,4.0/1}{
  \draw[very thick] (\dx,1.45)--(\dx+2.4,0);
  \draw[very thick] (\dx,0)--(\dx+2.4,1.45);
  \ifnum\flag=1 \draw[very thick] (\dx,0)--(\dx+2.4,0);\fi
  \draw[thick,dashed,teal!75!black] (\dx,1.45)--(\dx+2.4,1.45);
  \node[vertex] at (\dx,1.45) {$L_0$};
  \node[vertex] at (\dx,0) {$L_1$};
  \node[vertex] at (\dx+2.4,1.45) {$R_0$};
  \node[vertex] at (\dx+2.4,0) {$R_1$};
}
\node at (1.2,-0.65) {(a) Uniform};
\node at (5.2,-0.65) {(b) Determined};
\end{tikzpicture}
\caption{Both endpoints of the dashed target edge are occupied in both graphs, yet only the extra solid edge in (b) connects them and determines the target sum. Visual crossings are not vertices.}
\label{fig:edge}
\end{figure}

\begin{lemma}[Conditional shift]\label{lem:free}
Conditioned on the common graph and all of its edge sums, the shift at a target edge is uniform over the coordinate group if its endpoints lie in distinct connected components, and is uniquely determined otherwise.
\end{lemma}
\begin{proof}
Fix any realizable assignment of sums to the common edges; all vertex labelings consistent with these sums are equiprobable. For any group element $t$, adding $t$ to every left vertex in the connected component of the target's left endpoint and subtracting $t$ from every right vertex in that component defines a bijection on consistent labelings that preserves every common edge sum. When the target's right endpoint lies outside this component, the target sum shifts by $t$, proving uniformity even for composite cyclic groups $\mathbb{Z}_b$. Conversely, if both endpoints lie in the same component, any odd-length path between them expresses the target sum as an alternating sum of common edge values.
\qed\end{proof}

Figure~\ref{fig:edge} highlights why conditioning on common \emph{edge sums} rather than individual vertex labels is essential: fixing vertex labels directly would block the translation bijection in Lemma~\ref{lem:free}.

\begin{lemma}[Target connectivity]\label{lem:path}
Set $U=B_0B_1$. Fix at most $q$ distinct common complements and one distinct target complement before sampling $H_0,H_1$. The probability that the target's endpoints are connected in the common graph is at most
\begin{equation}\label{eq:path}
 \eta_p(q)=\sum_{i=1}^{s}\frac{q^{2i-1}}{U^i}+\frac{q^{2s}}{U^s}.
\end{equation}
Each power $q^j$ may be sharpened to the falling factorial $(q)_j$, taken to be zero for $j>q$.
\end{lemma}
\begin{proof}
Any shortest path between the target's left and right endpoints has distinct edges and odd length $2i-1$. For $2i-1<p$, fix an ordered tuple of $2i-1$ distinct common edges starting from the left target endpoint. Left-side collisions match the target with edge $1$, edge $2$ with edge $3$, and so on, while right-side collisions match edge $1$ with edge $2$, up to edge $2i-1$ with the target. Each side imposes $i$ disjoint equality constraints on $2i\le p$ distinct keys. By independence of $H_0$ and $H_1$ and $p$-wise independence of each, this event has probability $U^{-i}$, and at most $(q)_{2i-1}$ ordered tuples exist.

Any path of length exceeding $p$ begins with a prefix of $p$ distinct edges. Although the target plus $p$ edges form $p+1$ keys in total, the left-side constraints involve only the target and the first $p-1$ edges, while the right-side constraints involve only the $p$ edges without the target. Each side therefore touches at most $p$ keys and imposes $s=p/2$ disjoint pair equalities, occurring with probability $U^{-s}$ across at most $(q)_p$ ordered tuples. Applying a union bound over all lengths yields~\eqref{eq:path}.
\qed\end{proof}

\subsection{Public-Route Simulation}

\begin{theorem}[Two-table realization]\label{thm:mix}
As a function of the number $q$ of common points, define
\begin{align}
 \rho(q)={}&\frac{2q}{A}+\frac{q}{n}
    \left(2\sum_{j<d_*}s_j+s_{d_*}\right)
    +(2d_*+1)\eta_p(q). \label{eq:rho}
\end{align}
The protocol with these $R\ge1$ blocks realizes $\Flay$ in the sense of Definition~\ref{def:layout}. Its simulation error satisfies
\begin{equation}\label{eq:bound}
 \delta_{\Lay}\ \le\ \sum_{q=0}^{T-1}\min(1,\rho(q))^R
 \ \le\ \frac{T+R}{R+1}\rho(T-1)^R.
\end{equation}
\end{theorem}
\begin{proof}
Reversibility already ensures $A[\pi(z_i)]=U[z_i]$ on every call, so it remains to bound the simulation error of the public view. Fix $z\in\Inj(n,T)$ before drawing any maps, and compare two executions whose input lists share $q$ common points and differ on one additional target point each, with all inputs internally distinct. Share all public coins across both copies, and at each stage draw the common edge sums from their exact joint distribution before sampling the underlying vertex entries.

\paragraph{Stage coupling.}
Whenever both target edges have disconnected endpoints in the common graph, assign both targets the same freshly sampled uniform updated coordinate. This prescribes two possibly different target shifts, each obeying its exact conditional law by Lemma~\ref{lem:free}, and we complete each copy's private tables conditionally on its prescribed sums. If either target is blocked (either by a raw-complement collision with a common point or by connectivity in the common graph), continue both copies honestly while keeping common increments identical. Only the existence of this coupling is required; neither party executes the conditional sampler.

\paragraph{Bounding the first blockage.}
Pre-sample independent uniform target coordinates for every stage of the block, and track ideal targets that always adopt these pre-sampled values even after a blockage. Since common increments are drawn first, the common trajectories are independent of these ideal target values. Real and ideal targets agree until the first blockage, so the probability of any blockage in the block is at most the union bound of ideal bad events, avoiding any conditioning bias from earlier stages.

At the $Y$ stage, matching the full scrambled $X$ of some common point has probability at most $2q/A$ across the two targets by Lemma~\ref{lem:tri}. At chunk $j$, agreement on the untouched column suffix of length $v=\sum_{i>j}h_i$ costs at most $2^{-v}$; conditioned on the initial scramble and common trajectories, the ideal $Y$ and already-refreshed prefix match that common point with probability $1/(b\prod_{i<j}s_i)$. The product equals $s_j/(Ab)=s_j/n$. Counting both targets for $j<d_*$ and a single ideal complement at the final chunk $j=d_*$ (where the two ideal complements already coincide) gives the second term of~\eqref{eq:rho}.

For distinct raw complements, Lemma~\ref{lem:path} bounds target connectivity under the fresh stage hashes (duplicate common complements collapse to a single edge), incurring a factor of $2$ at the $Y$ stage, $2$ at each nonfinal chunk, and $1$ at the final chunk. Summing yields~\eqref{eq:rho}. Since public coins are shared and each fresh hash is averaged only after its inputs are fixed, the coupling preserves the joint law with $J$.

\paragraph{From one target to a $T$-tuple.}
An unobstructed block coalesces both targets completely, after which all subsequent coins are shared. On failure, condition on the complete history at the block boundary: the common points remain identical, and bijectivity keeps each copy's target distinct from its common points, so the next independent block obeys the same bound. After $R$ blocks, failure occurs with probability at most $\min(1,\rho(q))^R$.

For $0\le i\le T$, let $Z^{(i)}$ keep the first $i$ prescribed names of $z$ and sample the remaining $T-i$ entries uniformly without replacement from the unused names, independently of the layout coins, and define hybrid $i$ as $(J,\pi(Z^{(i)}))$. Comparing hybrids $i$ and $i-1$ by first sampling the $i$-th entry of $Z^{(i-1)}$ and coupling the prefixes with $q=i-1$ coalesces the prefixes except with probability $\min(1,\rho(i-1))^R$; conditioned on $\pi$, bijectivity makes the remaining suffix uniform among unused outputs, so coalesced prefixes couple identically on the suffix. Since any permutation preserves a uniform tuple even conditioned on $(J,\sigma)$, hybrid $0$ matches $\Simlay(V)$ while hybrid $T$ is the real release $(J,\pi(z))$, so the triangle inequality maximized over $z$ establishes the first bound in~\eqref{eq:bound}.

Finally, for $t=T-1>0$, nonnegativity of the coefficients in~\eqref{eq:rho} with zero constant term gives $\rho(q)\le (q/t)\rho(t)$. Bounding $\sum_{q=0}^{t}(q/t)^R$ by its final term plus $\int_0^t (x/t)^R\,dx$ yields the right-hand side of~\eqref{eq:bound}. For $T=1$, a single block mixes without failure.
\qed\end{proof}

\subsection{Linear-Hash Baseline}\label{sec:isolate}

Although Corollary~\ref{cor:main} would survive a logarithmic increase in private probes, stating the simpler multi-table variant isolates what the bipartite-graph analysis saves. Keep the same coordinate schedule, but at each stage draw $e$ independent public binary linear maps $H_1,\ldots,H_e$ into $[B]$ with $B=2^c$ and $e$ independent private arrays $F_1,\ldots,F_e$, adding all $e$ retrieved entries to the coordinate.

\begin{lemma}[Isolation]\label{lem:isolation}
Theorem~\ref{thm:mix} holds for this linear-hash variant with $\eta_p(q)$ in~\eqref{eq:rho} replaced by $(q/B)^e$. Each block requires $e(d_*+1)$ private probes and $eB(a+l)$ private bits.
\end{lemma}
\begin{proof}
Fix a target complement $v$ distinct from all $q$ common complements before drawing the stage maps. Linearity gives $\Pr[H_j(v)=H_j(v')]=\Pr[H_j(v\xor v')=0]=1/B$ for each common $v'$, so with probability at least $1-(q/B)^e$ at least one target cell is untouched by all common queries. Translating that cell by any group element preserves every common sum and shifts the target sum uniformly, supplying the exact conditional uniformity needed in Theorem~\ref{thm:mix}. All raw-complement bounds remain unchanged.
\qed\end{proof}

This variant relies only on pairwise collision probabilities. Substituting binary linear maps directly into Lemma~\ref{lem:path} would violate the path-probability bound, a failure already visible with three common queries in the falsification tests of Appendix~\ref{app:concrete}.

\section{Compiler Instantiation}\label{sec:params}

\subsection{Public Hash Circuits}

For a complement $v$ of $r$ bits, fix a polynomial basis of $\F_{2^r}$ and form the binary feature vector
\[
 \phi(v)=\big(1,\bin_r(v),\bin_r(v^3),\ldots,\bin_r(v^{p-1})\big).
\]
Multiply $\phi(v)$ by a uniform binary matrix with $c_0+c_1$ rows and split the output into $H_0(v)$ and $H_1(v)$. Any set of at most $p$ distinct inputs produces linearly independent vectors over $\F_2$: a nontrivial $\F_2$-linear dependency yields a nonempty subset whose odd power sums through $p-1$ vanish, squaring supplies all even power sums up to $p-1$, and the leading constant bit covers degree zero, contradicting invertibility of the Vandermonde matrix. Uniform matrix rows therefore produce $p$-wise independent outputs across distinct keys, mirroring the parity-check matrix of binary Bose--Chaudhuri--Hocquenghem codes.

Public hash coefficients never allow revealing the input $v$. The Boolean circuit squares $v$ once and computes consecutive odd powers by multiplying by $v^2$; in a polynomial basis, each field product and reduction requires $O(r^2)$ gates. The public field basis can be chosen by sampling monic polynomials and testing irreducibility for up to $L^3$ trials per degree: since an $\Omega(1/r)$ fraction of degree-$r$ monic polynomials are irreducible for $r=O(L)$, exhaustion occurs with negligible probability, in which case the sampler sets a public flag and defaults to the identity permutation with padded probes, preserving exact private replies while adding at most the flag probability to the statistical error. Appendix~\ref{app:concrete} lists the explicit bases used in finite experiments.

\subsection{Short Private Descriptions}

\begin{theorem}[Sparse-regime realization]\label{thm:sparse}
Assume $m+T\ge T\lambda$ and set $g=\sqrt{\log(L+1)}$. There exists a statistical realization of $\Flay$ as in Definition~\ref{def:layout} with negligible error using $O(TLg)$ private bits, $O(gL^3)$ public bits, $O(g)$ private word reads, and $O(gL^3)$ Boolean gates per image.
\end{theorem}
\begin{proof}
Round $T\sqrt{\lambda}$ up to a power of two to set $A$, and round $2T$ up similarly to set $B_0=B_1=B$. Choose $p=2\ceil{\log(2T)}$ and $R=\ceil{g}$. Then $b=\ceil{(m+T)/A}=\Omega(\sqrt{\lambda})$. For sufficiently large $\lambda$, size each binary chunk to at most $\lfloor(\log b)/2\rfloor$ bits so that $s_j\le\sqrt{b}$; since $m=\poly(\lambda)$, this requires $d_*=O(1)$ chunks. Finitely many small instances may fall back to an explicit table of a uniform permutation.

For all $q\le T$,
\[
 \eta_p(q)\le\frac{T}{B^2}\sum_{i\ge 0}4^{-i}+2^{-p}=O(1/T).
\]
The raw-complement collision terms contribute $O(T/A+Td_*/(A\sqrt{b}))=O(\lambda^{-1/2})$, so $\rho(T-1)=O(\lambda^{-1/2})$ and the error bound~\eqref{eq:bound} is negligible in $\lambda$. Padding beyond $m$ costs at most $(T+A)w=O(T\lambda)$ bits and satisfies $n<2(m+T)$. Each block stores $O(TL)$ private bits and performs $O(1)$ private reads returning $O(L)$-bit shifts; each stage uses $O(pL^2)$ gates and $O(pL^2)$ public bits. Summing over $R$ blocks yields the stated bounds. Uniform shifts in $\mathbb{Z}_b$ are drawn by rejection sampling from $l$-bit strings (defaulting to zero after $L^2$ failures), adding negligible statistical distance over polynomially many draws, and the same applies to the simulator's shuffle without replacement.
\qed\end{proof}

\paragraph{Separating the two savings.}
Instantiating Lemma~\ref{lem:isolation} with the same $B$ and $e=\ceil{\log(2T)}$ makes the stage failure term at most $2^{-e}\le 1/(2T)$, giving negligible error with $O(TL^2g)$ private bits and $O(Lg)$ private probes per image. Each linear map takes $O(L^2)$ gates, so the isolation baseline already fits inside the polylogarithmic budget required by Theorem~\ref{thm:reduce}. The bipartite-graph analysis saves a factor of order $\log T$ in both private state and hidden probes.

\subsection{Communication Complexity}

\begin{corollary}[One copy of the initial memory]\label{cor:main}
Under one-way functions, using the connected components of GSY~\cite{GSY}, there is a scheme privately realizing $\Fgram$ as in Definition~\ref{def:gram} with total communication
\[
 M+\tO(T\lambda)
\]
at a fixed logarithmic word-size constant.
\end{corollary}
\begin{proof}
In the sparse regime $m+T\ge T\lambda$, Theorem~\ref{thm:sparse} supplies the layout simulator and negligible $\delta$ in~\eqref{eq:compiler}. The shift arrays occupy $O(Tg)$ words and receive $O(Tg)$ requests across the execution. Placing each array in its own small private memory with $\Theta(T)$ ports, or concatenating them in a single private store with public base offsets, satisfies all hypotheses of Theorem~\ref{thm:reduce}, using PRFs and PRGs black-box as in~\cite{GSY}.

In the complementary dense regime $m+T<T\lambda$, invoke Theorem~7 of GSY~\cite{GSY} directly: the extra $M$ bits in their $2M+\tO(T\lambda)$ bound satisfy $M<T\lambda w=\tO(T\lambda)$, completing the uniform bound across all regimes.
\qed\end{proof}

\paragraph{Tighter accounting for GSY at fixed word size.}
The $2M$ leading term in~\cite{GSY} arises from relaxing their recursion. Retaining their exact four-images-per-word packing from Equation~(10) of~\cite{GSY} with $u_0=m$ gives
\[
 u_{i+1}=\ceil{(u_i+T)/4}\le u_i/4+(T+3)/4
\]
above the base case, so $u_i\le 4^{-i}m+(T+3)/3$. Summing $(u_i+T)w$ over the $O(\log m)$ recursive levels yields $\frac{4}{3}M+O(Tw\log m)$ without modifying their protocol, while all remaining terms stay $\tO(T\lambda)$. Relative to this sharper baseline, eliminating the recursive maps removes one quarter of the leading term.

\paragraph{Explicit overhead under the GSY cost model.}
Remark~9 of~\cite{GSY} records an additive term of $O(T\lambda\log^2 T\log^3 M\log\log T)$. Our cache and concatenated shift arrays together perform $O(TL)$ small-memory calls over $O(TL)$ words. Since $T\ge\lambda$ and $m\le\poly(\lambda)$, we have $L=\Theta(\log T)$, fitting within the same conventional memory budget up to constant factors. One balanced-ROM layer costs no more than the sum of recursive layers in~\cite{GSY}, and the $O(TgL^3\lambda)$ permutation logic and padding also fit, giving $M+O(T\lambda L^5\log L)$ under the unmodified stores. Section~\ref{sec:sharp} modifies both the masking covers and the cache to sharpen this additive bound further.

\paragraph{Linear local work.}
Although communication approaches one copy of $M$ when $M$ dominates the additive term, the garbler still evaluates all $n$ physical placements and the evaluator still stores the masked array. At fixed finite parameters, the asymptotic coefficient does not by itself imply that total traffic is close to $M$.

\subsection{Information-Theoretic Bounds}

\paragraph{Private description support bound.}
Fix $r\le n$ distinct names, and suppose $(J,\pi(z))$ lies within total variation distance $\delta$ of $(J,V_r)$, where $V_r$ is an independent uniform ordered $r$-tuple without replacement. Suppose a decoder given $J$ and $s_{\rm priv}$ private bits recovers $\pi(z)$ with probability at least $1-\gamma$, where $\delta+\gamma<1$. Fix decoder coins achieving at least this average success. For each realization $j$ of $J$, the decoder's image over all private strings has cardinality at most $2^{s_{\rm priv}}$. Membership in this set has probability at least $1-\gamma$ in the real distribution and at most $2^{s_{\rm priv}}/(n)_r$ in the ideal distribution, yielding
\begin{equation}\label{eq:support}
 s_{\rm priv}\ge\log\big((n)_r(1-\delta-\gamma)\big).
\end{equation}
Taking $r=n$ recovers the full-permutation barrier even under small recovery error: if $n=(1+o(1))m$, $w=(C+o(1))\log m$, and $\delta+\gamma\le 1/2$, any separately recoverable uniform map requires at least $(1/C-o(1))M$ bits since $\log(n!)=n\log n-O(n)$.

For static realizations in Definition~\ref{def:layout}, $r=T$ and $\gamma=0$, forcing $\Omega(TL)$ private bits in the sparse regime. Theorem~\ref{thm:sparse} sits within a factor $O(g)$ of this lower bound, and any arbitrarily slowly diverging block count $R$ still yields negligible projection error. Note that~\eqref{eq:support} constrains statistical layouts; computational security alone does not make the support test efficient.

\begin{proposition}[Single-word index lower bound]\label{prop:index}
Fix the program that returns the word stored at its input address. Suppose $(F,e,d)$ have fixed bit-lengths summing to $s$, and that correctness error on every database and every address is at most $\epsilon<1/m$. Then
\[
 |F|+|d|\ge M+\log(1-m\epsilon)-|e|.
\]
\end{proposition}
\begin{proof}
Given $(F,e,d)$, an unbounded decoder encodes all $m$ addresses and runs evaluation on independent copies. By a union bound, it reconstructs a uniform database $D$ with probability at least $1-m\epsilon$. For any fixed decoder random tape, at most $2^s$ databases lie in the decoder's range, so the recovery probability over uniform $D$ is at most $2^{s-M}$. Averaging over decoder coins yields $1-m\epsilon\le 2^{s-M}$, and rearranging completes the proof.
\qed\end{proof}

Under projective input encodings, $|e|=O(w\lambda)$, confirming that one copy of $M$ is the right communication target whenever encoding state is short. Since the decoder uses secret encoding state unavailable to the evaluator, Proposition~\ref{prop:index} implies no lower bound on the number of RAM accesses.

\section{Sharper Memory Overhead}\label{sec:sharp}

Retaining the layout realization of Theorem~\ref{thm:sparse}, we refine two surrounding components of the compiler by exploiting independence from fresh public coins: a smaller fixed-set masking family protects the offsets queried at each leaf of $\From$, and a bucketed cache implements the caller's dictionary in two calls to $\Fpriv$ per step. The logical addresses are fixed by $(P,D,x)$, whereas the leaf offsets become fixed once the route is determined.

\begin{theorem}[Sharper additive overhead]\label{thm:sharp}
In the model of Section~\ref{sec:model}, using the connected memory interfaces of Section~\ref{sec:reduce} and the width-sensitive tri-state bound~\eqref{eq:wide}, there is a scheme privately realizing $\Fgram$ under one-way functions with total communication
\[
 M + O\bigl(T\lambda L^3(\log(L+1))^{3/2}\bigr).
\]
\end{theorem}

\subsection{Fixed-Set Masking Covers}

Set $g=\sqrt{\log(L+1)}$ and $Q=\ceil{Lg}$, and consider a single balanced-ROM leaf holding $N$ words with $Q$ access slots. In the garbled interactive table of GSY~\cite[Eq.~(3), Figs.~2--3]{GSY}, each row $y\in[N]$ is associated with a set $S_y$ of masking keys, and its mask equals the XOR of PRF evaluations at $y$ under the keys in $S_y$ together with the evaluation at $y$ of a secret random polynomial of degree less than $Q$ over $\F_{2^w}$. For the completed set $X\subseteq[N]$ of queried offsets, the keys in $\bigcup_{x\in X}S_x$ are exposed. The masking family only needs to leave at least one unexposed witness key outside this union for every unqueried row $y\notin X$.

\begin{lemma}[Fixed-set cover]\label{lem:cover}
For any fixed subset $X\subseteq[N]$ of size at most $Q$ independent of the following public hashes, there is a key family of fewer than $4Q^2$ keys such that the probability that some unqueried row $y\notin X$ lacks an unexposed witness key is at most $N2^{-Q}$.
\end{lemma}
\begin{proof}
Let $B$ be the smallest power of two at least $2Q$, and sample $Q$ independent uniform binary linear maps $H_1,\ldots,H_Q$ mapping offset bits to $\log B$ bits. Define
\[
 S_y = \{(j,H_j(y)) : 1\le j\le Q\}.
\]
For any fixed $y\notin X$ and any map $H_j$, the probability that $H_j(y)$ collides with $H_j(x)$ for some $x\in X$ is at most $|X|/B\le 1/2$. Independence across the $Q$ maps bounds the probability of collision in all $Q$ maps by $2^{-Q}$, and a union bound over all $y\notin X$ yields the claim.
\qed\end{proof}

\paragraph{Sufficiency of fixed-set covers.}
We preserve the garbling and slot schedule of GSY and replace only the key universe and membership predicates. Within the garbled circuit, each membership predicate takes the exact same index wires as the one-hot gates; releasing an exposed key based on an external cleartext index would break soundness. Fix $(P,D,x)$ and the layout, and pad each feasible leaf's offset list with zeros as in Lemma~\ref{lem:lbrom} so that every leaf has a prescribed offset set $X$ independent of the cover hashes. Sampling all cover hashes at setup (independently across leaves, and independently of the cache and permutation coins) bounds the global probability of a missing witness across all leaves by $n2^{-Q}$ via Lemma~\ref{lem:cover}. This bad event affects privacy only.

Conditioned on a feasible trace and good cover hashes, the key-delivery and wire hybrids in Lemmas~10--11 of~\cite{GSY} depend only on the actual membership bits and transfer verbatim. Once inactive delivery rows are erased, unexposed keys appear solely inside the masked table. Replacing their PRFs by independent random functions gives every unqueried row $y\notin X$ a fresh random value at its witness pair $(\text{witness key},y)$ that appears in no other row, making all unqueried rows jointly uniform even given the masking polynomial. On the queried set $X$, the Vandermonde evaluation matrix of the degree-$(<Q)$ polynomial has full row rank, masking all queried rows jointly. The leaf simulator therefore samples the masked array uniformly, draws one key per exposed index, and executes the slot and adapter simulation of Lemma~\ref{lem:lbrom} without testing for missing witnesses, while the proof folds missing-witness failures into $\Bad$ for the coupling~\eqref{eq:coupled}.

\paragraph{Per-slot communication.}
Each slot delivers $QB=O(Q^2)$ keys at $O(w\lambda)$ bits each. Computing the $Q$ linear hashes and all key equality tests requires $O(QL\log B+QB\log B)$ Boolean gates; one-hot garbling, translations, and output gates cost $O(wL\lambda)$ bits, and polynomial evaluation costs $O(Qw^2\lambda)$ bits~\cite[Eq.~(5)]{GSY}. Public hash descriptions take $O(QL\log B)$ bits per leaf. Since $w=\Theta(L)$, total per-slot overhead is $O(\lambda Q^2 L)$, while the $Nw$ masked data bits are transmitted once.

\subsection{Constant-Call Bucketed Cache}

We invoke the width-sensitive tri-state memory bound recorded in Table~1 of~\cite{merge}: for $s$ requests over $O(s)$ records of internal payload width $W\ge\log s$, private-memory communication under one-way functions is
\begin{equation}\label{eq:wide}
 O\bigl(s\lambda(W+\log^2 s)\log s\log\log s\bigr).
\end{equation}
This width dependence follows directly from Section~6 and Appendix~B.3 of~\cite{HKO}: address metadata, eviction schedules, and recursive position maps store path labels independently of $W$, while only the data tree carries the wider payload. Scans and evictions perform $O(1)$ work per payload bit at ordinary tree nodes and $O(\log s\log\log s)$ at the stash, summing to $O(\log s\log\log s)$ gates per payload bit per request across $O(\log s)$ levels. Running parallel payload wires under identical control selectors adds $O(s\lambda W\log s\log\log s)$ to the narrow-word cost $O(s\lambda\log^3 s\log\log s)$ without altering path distributions or causal dependencies. Record initialization fits within the same bound, and the emulated RAM retains word width $w$.

To implement the cache with two private calls per RAM step, allocate $B'$ buckets (the smallest power of two at least $T$), each holding $L$ slots storing an address, a word, and a validity bit. Sample a public $L$-wise independent hash mapping logical addresses into $[B']$, independently of all layout coins, by evaluating a random degree-$(<L)$ polynomial over a binary extension field of size at least $m$ and truncating to $\log B'$ bits. Horner's rule evaluates this hash in $O(L^3)$ ordinary Boolean gates while keeping both the address and bucket index hidden.

Each step reads one bucket as a single $W=O(L^2)$-bit record, scans all $L$ slots linearly to locate either the matching address or the first empty slot, retains the record until the balanced-ROM reply returns, and writes the updated bucket back unconditionally. This uses two private calls and $O(L^2)$ local gates with no early exit; if a bucket overflows, the circuit takes a fixed fallback branch without opening a failure flag. In the ideal logical execution, at most $T$ distinct addresses are fixed before the hash is sampled, and repeated accesses consume no new slots. The probability that any fixed bucket receives at least $L$ distinct addresses is at most $\binom{T}{L}/(B')^L$, so a union bound yields
\[
 \eps_{\rm cache} \le B'(e/L)^L,
\]
which is negligible and carries over to the real cache up to the first overflow. Substituting $s=O(T)$ and $W=O(L^2)$ into~\eqref{eq:wide} bounds total cache communication by $O(T\lambda L^3\log L)$ bits.

\subsection{Combined Communication Bound}

\begin{proof}[Theorem~\ref{thm:sharp}]
Set $m'=\max(m,T\lambda-T)$, pad the database with $m'-m$ unaddressed zero words, and put $L'=\ceil{\log(m'+T)}=O(L)$. Apply the sparse-regime permutation of Theorem~\ref{thm:sparse} over $m'+T$ with dummy names $m'+i$. Every physical address fits in $w$ bits since $n<2(m'+T)\le 4m^2$, and total padding satisfies $nw\le M+O(T\lambda L)$. The CPU still addresses $[m]$. Even when $n\ge 2(m+T)$, the proof of~\eqref{eq:coupled} applies because the fresh dummy names remain disjoint from $[m]$ and all positions still fit in one word.

Let $F$ be the smallest power of two at least $8T/Q$, and partition the $n$ physical positions evenly across $F$ leaves of quota $Q$ so that $FQ=O(T)$ for sufficiently large parameters. Under uniform distinct positions, the expected load per leaf is at most $Q/8+T/n\le Q/4$, giving leaf-overflow probability at most $F(e/4)^Q$ by Section~\ref{sec:reduce}. Routing $O(T)$ ports of $O(L)$-bit bundles through $O(L)$ tree levels costs $O(T\lambda L^3)$ by Theorem~3 of~\cite{GSY}, and the $FQ$ leaf slots cost $O(T\lambda L^3 g^2)=O(T\lambda L^3\log L)$.

The uncompressed permutation tables occupy $O(Tg)$ narrow words and receive $O(Tg)$ requests, costing $O(Tg\lambda L^3\log L)=O(T\lambda L^3(\log(L+1))^{3/2})$ bits by~\eqref{eq:wide}; their image circuits cost $O(Tg\lambda L^3)$ bits. Combining with the cache, CPU, input labels, and decoders shows that the private table requests dominate the additive term.

\paragraph{Simulation.}
Appending the independent public hash descriptions for the cache and leaves to both $R_z$ and $I$ in Section~\ref{sec:sim} preserves their distance bound $\delta$. Define $H_1$ to retain the real tuple whenever the route overflows, the cache hash overfills a bucket on the fixed logical trace, or a completed leaf lacks a witness; outside this union, the cache implements the same private dictionary and the leaf argument above supplies the connected simulator. In $H_2$, sample both hash families independently and run the simulator on the public route without inspecting the logical trace.

Under the ideal distribution, leaf overflow occurs with probability at most $F(e/4)^Q$, bucket overflow on the fixed logical addresses with probability at most $B'(e/L)^L$, and missing witnesses (whose completed offset sets are independent of the cover hashes for each feasible ideal route) with probability at most $n2^{-Q}$ across all leaves. Applying~\eqref{eq:coupled} yields
\[
 \mathrm{Adv}_{\Pi,\Sim}\le
 \eps_{\rm cmp}+\delta+F(e/4)^Q+B'(e/L)^L+n2^{-Q},
\]
while replacing $\eps_{\rm cmp}$ by $\eps_{\rm cor}$ and dropping $n2^{-Q}$ (which affects privacy only) bounds correctness error.
\qed\end{proof}

\paragraph{Adaptive scope.}
As with the permutation itself, an input sequence chosen after inspecting the public cache or cover hashes could induce collisions; the fixed-set argument targets single-execution garbled RAM rather than adaptive oblivious data structures, and leaves the garbler's linear initialization work over all $M$ bits intact.

\section{Multiscale Read Lower Bounds}\label{sec:multi}

The constructions in Sections~\ref{sec:reduce}--\ref{sec:sharp} achieve communication $M+\tO(T\lambda)$ by storing a single masked copy of $D$. We now ask a layout-independent question: once \emph{any} single-execution garbled RAM approaches one copy of $M$, how many physical cells must its evaluator read? A plain RAM evaluates our query in $T-1$ reads. At low space redundancy, however, single-execution privacy alone forces a heavy read tail and $\Omega(T\log T)$ expected reads on every fixed database, without assuming a static permutation, an online schedule, or bounded preprocessing.

\subsection{Multiscale Read Model}

We use only the real and ideal experiments for $\Fgram$ in Section~\ref{sec:model}. Two instances of the same program with equal outputs have the same ideal distribution, so their real views are computationally indistinguishable by the triangle inequality. We allow efficient observers with fixed polynomial-length advice and uniform negligible distinguishing advantage over fixed instance families $(D,x)$ sharing the same output. Write $C=|F|+|d|$ (including cell padding) and $E=|e|$ for the fixed sizes charging all database-dependent setup state, and let $Q$ count the distinct $B$-bit cells of $(F,d)$ whose initial contents are read during evaluation and decoding (cells overwritten before any read do not count; reading $X$ and local computation are free, and accesses may be adaptive in any order). Set
\[
 k = T-1,\qquad r = C+E-M,\qquad R = \frac{M}{\max(r,0)+w}.
\]
Larger $R$ corresponds to lower joint redundancy $r$. Note that $R\le M/w=m$ whenever $r\ge 0$.

\begin{theorem}[Read tails across space budgets]\label{thm:multi}
There exists an explicit $T$-step program on $O(w)$ input bits returning one $w$-bit word with the following property. Let a correct private garbled RAM for it satisfy $B=\Theta(w)$ and $E\le(1-\gamma)M$ for a fixed constant $0<\gamma<1$. Then $r\ge 0$ for sufficiently large parameters, and for every fixed database with independent uniform input there exist constants $c_0,c_1>0$ such that
\begin{align}
 R\ge k:\quad &\Pr[Q\ge c_0 t]\ge c_1 k/t \qquad (k\le t\le R),\label{eq:tailmain}\\
 1\le R<k:\quad &\Pr\big[Q\ge c_0 R(1+\log(k/R))\big]\ge c_1,\label{eq:ranktail}\\
 R<1:\quad &\Pr\big[Q\ge c_0(1+\log k/\log(1+1/R))\big]\ge c_1.\label{eq:widetail}
\end{align}
The same bounds hold on every fixed instance outside an exceptional set of output words of relative size $O((1+R/k)2^{-7w/8})$, with probability over the coins of one fresh execution alone.
\end{theorem}

Integrating~\eqref{eq:tailmain} and combining with~\eqref{eq:ranktail} yields the continuous tradeoff
\[
 \mathbb{E}Q = \Omega\big(\min(k,R)(1+|\log(k/R)|)\big)\qquad (R\ge 1).
\]
Hence $r+w=o(M/T)$ forces $\omega(T)$ expected reads, and $R\ge T^{1+\xi}$ for constant $\xi>0$ forces $\Omega(T\log T)$ expected reads. Across all regimes, any read cap $q_{\max}$ exceeded with at most negligible probability must satisfy $q_{\max}(r+w)=\Omega(M)$.

\paragraph{The selector program.}
Identify words with $\mathbb{K}=\F_{2^w}$. For $q=(u,v,a,s,c)\in\mathbb{K}^4\times\bits$, define
\[
 f_D(q) = \sum_{i=0}^{k-1} a^i D\big[[u\iota_i+v]_m\big],\qquad
 b_D(q) = c\xor\langle s,f_D(q)\rangle_2,
\]
where $\iota_i\in\mathbb{K}$ represents $i$, $[\,\cdot\,]_m$ reduces a bit string modulo $m$, and $\langle\cdot,\cdot\rangle_2$ is the binary inner product over $w$ bits. On input $(q,y_0,y_1)\in\mathbb{K}^4\times\bits\times\mathbb{K}^2$ ($6w+1$ bits), return
\[
 P^D(q,y_0,y_1) = y_{b_D(q)}.
\]
This conditional-disclosure structure~\cite{GKW} executes in $k$ reads plus one final step with $O(1)$ registers and $O(w^2)$ gates per step. Under uniform input, $b_D(q)$ is fair even on $D=0$, so the output is uniform conditioned on $(D,q)$. Taking $a=0$, sweeping $v$ over all addresses with unit vectors $s$, $c=0$, and two distinct known words recovers every bit of $D$ on fresh copies except with negligible probability, forcing $r=C+E-M\ge 0$ (and hence $C\ge M-E\ge\gamma M$) for sufficiently large parameters.

\subsection{Branching Replay on Erased Bits}

Define the dyadic scales
\[
 t_i = k 2^i,\qquad 0\le i\le \lfloor\log\max(1,R/k)\rfloor,\qquad
 g_i = \lfloor m/t_i\rfloor.
\]
Since $t_i\le\max(k,R)\le m$, every scale satisfies $g_i\ge 1$ and $m/(2t_i)\le g_i\le m/t_i$. At a fixed scale $(t,g)=(t_i,g_i)$, set $n_g=M-E-2gw$ and $h=\ceil{w/8}$. Since $M-E\ge\gamma M$, $2gw\le 2M/k=o(M)$, and $C\ge M-E$, we have $0<n_g<C$ for sufficiently large parameters.

Independently sample a uniform set $J$ of $n_g$ bit positions in $(F,d)$ and erase all remaining initial bits. Fixing fresh evaluation and decoding tapes across branches, execute on the partial object while keeping writes local: each first read of an erased initial bit branches on both binary values (retaining each choice for subsequent reads and resolving multiple missing bits in a cell in fixed order), halting any branch that requests an $(h+1)$-st distinct erased initial bit. Collect all completed output words in $\mathcal{L}_g$.

\begin{lemma}[Partial evaluation]\label{lem:release}
The list $\mathcal{L}_g$ has size at most $2^h$ and is computable in polynomial time. Whenever the genuine run with the same tapes reads at most $h$ erased initial bits, its output belongs to $\mathcal{L}_g$.
\end{lemma}
\begin{proof}
For fixed tapes and $J$, each next access address is determined by prior choices, so the branching tree has depth at most $h$ and at most $2^h=\poly(\lambda)$ leaves. Imposing a public polynomial time cutoff valid on genuine runs keeps the list test efficient, and bounded rejection sampling of $J$ adds negligible error. Following the true erased bit values reproduces the genuine run by induction without assuming correctness on other branches.
\qed\end{proof}

\paragraph{Single exceptional set across all scales.}
For a uniform word $V$, run $\Sim(1^\lambda,P,V)$ and form its list $\mathcal{L}_g$ using an independent sample $J$ and tapes; let $a_{g,y}$ be the probability that $y\in\mathcal{L}_g$. Since $|\mathcal{L}_g|\le 2^h$, we have $\sum_y a_{g,y}\le 2^h$. Exclude any word $y$ for which $a_{g,y}>kg/(4096m)$ at some scale $g_i$. The number of excluded words is at most
\[
 \sum_{g\in\{g_i\}} 4096\cdot 2^h\frac{m}{kg} \le 16384\cdot 2^h\max(1,R/k),
\]
which is a relative fraction $O((1+R/k)2^{-7w/8})=O(m^{-5/2})$.

\paragraph{Two assignments of one target word.}
Fix a nonexceptional $y$, draw a uniform database $D$, and garble once. A reconstructor receives $e$, $J$, and the original bits at $J$, together with independent uniform words $V_q$ and independent replay tapes for every $(q,z)$. For each $q$, it tests both $z\in\bits$ by setting $y_z=y$ and $y_{1-z}=V_q$, forming the corresponding input encodings from $e$, and computing the partial-evaluation lists; it predicts $\widehat{b}(q)=z$ if $y$ appears uniquely in list $z$, and $\bot$ otherwise.

The true assignment $z=b_D(q)$ has output $y$; letting $Z_J$ count erased initial bits in its genuinely read cells, $y$ enters its list whenever $Z_J\le h$ and correctness holds. The wrong assignment has output $V_q$: for each fixed $(D,q,V_q)$, testing whether $y\in\mathcal{L}_g$ inspects only a single view with independent coins using $(y,g)$ as $O(w)$-bit advice, so single-execution privacy replaces it by the simulator at $V_q$, giving probability at most $a_{g,y}+\negl(\lambda)$ after averaging over $V_q$. By a union bound on these two marginal events (never giving a distinguisher two encodings simultaneously), for uniform $q$,
\begin{equation}\label{eq:releaseerror}
 \Pr[\widehat{b}(q)\ne b_D(q)]
 \le \Pr[Z_J>h] + \frac{kg}{4096m} + \negl(\lambda).
\end{equation}

\subsection{Partial Prediction to Tails}

\begin{lemma}[Separation of selectors]\label{lem:release-distance}
If two databases $D,D'$ differ in at least $g$ logical words for $1\le g\le m/k$, then $\Pr_q[b_D(q)\ne b_{D'}(q)]\ge kg/(256m)$.
\end{lemma}
\begin{proof}
Each reduced affine address is pairwise independent and hits every address with probability at least $1/(2m)$, so a single visit hits a differing word with probability at least $g/(2m)$. By the second-moment bound of Theorem~\ref{thm:whole}, at least one differing word is visited with probability at least $(kg/(2m))/(1+kg/(2m))\ge kg/(4m)$. Uniform $a$ avoids the roots of the nonzero difference polynomial with probability at least $1-(k-1)2^{-w}\ge 1/2$, and independent uniform $s$ separates the resulting distinct field elements with probability $1/2$, cancelling $c$.
\qed\end{proof}

\paragraph{Error-tolerant counting.}
Fix $J$ and all side randomness at scale $g$. Each of the at most $2^{E+n_g}=2^{M-2gw}$ descriptions fixes one predictor $\widehat{b}$ (counting $\bot$ as wrong). By Lemma~\ref{lem:release-distance} and the triangle inequality, any two databases achieving error fraction strictly below $kg/(512m)$ against $\widehat{b}$ differ in fewer than $g$ words and therefore lie in a Hamming ball of size at most $\sum_{i=0}^{g-1}\binom{m}{i}2^{wi}\le(m2^w)^g\le 2^{5gw/4}$ (using $w\ge 4\ceil{\log(2M)}$ so $m<2^{w/4}$). Over uniform $D$, the probability of error rate below $kg/(512m)$ is at most $2^{-3gw/4}$. Averaging over side randomness and combining with~\eqref{eq:releaseerror} gives
\begin{equation}\label{eq:badmask}
 \Pr[Z_J>h] \ge \frac{kg}{512m}(1-2^{-3gw/4}) - \frac{kg}{4096m} - \negl(\lambda).
\end{equation}

\paragraph{Short traces rarely read many erased bits.}
Conditioned on the genuine true-assignment trace (which is independent of $J$), $BQ$ initial bit positions are read, while the erased fraction satisfies
\[
 \delta_g = \frac{C-n_g}{C} = \frac{r+2gw}{C} \le \frac{3}{\gamma\min(t,R)}
\]
since $r\le M/R$, $gw\le M/t$, and $C\ge\gamma M$. By sampling without replacement,
\[
 \Pr_J[Z_J>h\mid\text{trace}]
 \le \binom{BQ}{h+1}\delta_g^{h+1}
 \le \left(\frac{eBQ\delta_g}{h+1}\right)^{h+1}.
\]
With $B\le\beta w$ for constant $\beta\ge 1$ and $c_*=\gamma/(2048\beta)$, any trace with $Q<c_*\min(t,R)$ makes the base at most $24e/2048<1/16$, bounding this tail by $2^{-4(h+1)}\le 2^{-w/2}=o(1/m)$. Since $kg/m\ge 1/m$, inequality~\eqref{eq:badmask} implies
\begin{equation}\label{eq:shorttrace}
 \Pr\big[Q\ge c_*\min(t,R)\big] \ge \frac{k}{2048t}
\end{equation}
on true trials for sufficiently large parameters. This proves the tail bound for $R\ge k$ and gives constant probability of $\Omega(R)$ reads for $R<k$.

\subsection{Binary Rank Bound}

For $R<k$, set $g=\min(\ceil{m/R},\lfloor\gamma m/8\rfloor)$ so that $g/m=\Theta(\min(1,1/R))$, and write $A(q)\in\F_2^M$ for the coefficient vector of the binary linear equation $b_D(q)\xor c=\langle s,f_D(q)\rangle_2$ on the $M$ bits of $D$.

\begin{lemma}[Mass in a binary subspace]\label{lem:binaryrank}
For every fixed subspace $W\subseteq\F_2^M$ of dimension at most $M-gw$, $\Pr_q[A(q)\in W]=O(m/(kg))$.
\end{lemma}
\begin{proof}
Draw $d\in W^\perp$ uniformly and independently of $q$. Character orthogonality and averaging over uniform $s$ give $\Pr_q[A(q)\in W]=\mathbb{E}_{q,d}(-1)^{\langle A(q),d\rangle_2}=\Pr_{u,v,a,d}[f_d(q)=0]$. The probability that $d$ has fewer than $g/2$ nonzero words is at most $(m2^w)^{g/2}/2^{gw}\le 2^{-3gw/8}$. Otherwise, $k$ affine visits miss the support of $d$ with probability at most $1/(1+kg/(4m))$, and avoiding roots of $f_d$ fails with probability at most $(k-1)2^{-w}$.
\qed\end{proof}

\paragraph{Non-branching cell replay.}
Put $S=C/B$ and retain a uniform set of $s_0=\lfloor(M-E-2gw)/B\rfloor$ cells, so $s_0=\Theta(m)$ and $S-s_0=O(m/R)$. Fix a target $y$ and a distinct rival word, and replay both assignments for each $q$ without branching, aborting on the first missing initial cell. Simultaneous correctness across all $2^{4w+2}$ runs prevents any wrong assignment from returning $y$, so every covered true trial yields the linear equation $A(q)\cdot D$. By Lemma~\ref{lem:binaryrank}, whenever the coverage fraction $p_J$ exceeds $O(m/(kg))$, the covered rows have rank above $M-gw$, leaving at most $2^{gw}$ databases consistent with the $E+s_0B\le M-2gw$ available bits; hence $\mathbb{E}p_J\le O(m/(kg))+2^{-gw}+\negl(\lambda)$.

For $0\le h'\le s_0/2$, monotonicity of $\binom{s_0}{Q}/\binom{S}{Q}$ gives
\[
 \Pr[Q\le h'] \le \mathbb{E}p_J\frac{\binom{S}{h'}}{\binom{s_0}{h'}}
 \le \mathbb{E}p_J\big(1+O(1/R)\big)^{h'}.
\]
For $1\le R<k$ with sufficiently large $k/R$, taking $h'=\lfloor c'R\log(k/R)\rfloor$ for small constant $c'>0$ bounds the ratio by $\sqrt{k/R}$ while $\mathbb{E}p_J=O(R/k)$, giving $\Pr[Q\le h']<1/2$ (bounded $k/R$ follows from~\eqref{eq:shorttrace} at $t=k$). For $R<1$, taking $h'=\lfloor c'\log k/\log(1+1/R)\rfloor$ bounds the ratio by $\sqrt{k}$ while $\mathbb{E}p_J=O(1/k)$, giving $Q\ge h'+1$ with probability at least $1/2$.

\begin{proof}[Completion of Theorem~\ref{thm:multi}]
Every true trial outputs the fixed word $y$. Since an efficient observer given $(F,X,d)$ can run evaluation with fresh coins and test any threshold on $Q$ (using the threshold as $O(w)$-bit advice), single-execution privacy transfers the true-trial bounds to every fixed instance outputting $y$ up to negligible error (using the common exceptional set for the list argument, and all $y$ for the rank argument). For $k\le t\le R$, picking the largest $t_i\le t$ satisfies $t/2<t_i\le t$ and gives~\eqref{eq:tailmain} via~\eqref{eq:shorttrace}; the previous paragraph gives~\eqref{eq:ranktail} and~\eqref{eq:widetail}. Averaging over uniform input for any fixed database loses at most a factor of $2$ since the output is uniform. Integrating~\eqref{eq:tailmain} over $k\le t\le R$ gives $\Omega(k(1+\log(R/k)))$ expected reads, and the endpoint probability $c_1 k/R$ is at least inverse polynomial.
\qed\end{proof}

\subsection{Implications}

\paragraph{Equal-word inputs and read caps.}
For every nonexceptional $y$, the lower bounds hold even on inputs $(q,y,y)$ whose output is $y$ independently of $D$: although a plaintext program could check $y_0=y_1$ and skip memory altogether, a private garbled RAM must hide which input produced $y$. Furthermore, if $\Pr[Q>q_\eta]\le\eta$ for $0<\eta\le c_1/2$ and $R\ge k$, substituting $t=\min(R,c_1 k/(2\eta))$ into~\eqref{eq:tailmain} forces $q_\eta=\Omega(\min(R,T/\eta))$. Under projective encodings ($E=O(w\lambda)$) and communication $M+\tO(T\lambda)$ at $m=\lambda^5,T=\lambda$, we get $\mathbb{E}Q=\Omega(T\log T)$ and any negligible-failure cap must exceed $\lambda^3/\poly(\log\lambda)$, ruling out a $\tO(T\lambda)$ worst-case read cap independently of our upper bound.

\paragraph{Single-word equality variant and tightness.}
For $R\ge k$, returning $y$ when $f_D(q)=z$ on one of four equal $\ceil{w/4}$-bit lanes and $0^w$ otherwise yields the same tail and cap bounds for all nonexceptional $y$ (excluding a $O(m^{-3/2})$ fraction using the simulator at $0^w$ and trying all $U=2^{\ceil{w/4}}$ guesses on the same sample). Finally, a random variable $Z=k2^i$ with mass proportional to $2^{-i}$ on $0\le i\le\lfloor\log(R/k)\rfloor$ satisfies $\Pr[Z\ge t/2]=\Omega(k/t)$ yet has mean $\Theta(k(1+\log(R/k)))$, showing that stronger mean bounds cannot be deduced from~\eqref{eq:tailmain} alone. While the erasure technique relates to memory checking~\cite{BKV}, our proof requires no online checker or correctness on altered views, relying instead on single-execution privacy; it yields no logarithmic communication multiplier.

\section{Comparison with Prior Work}\label{sec:comparison}

\paragraph{Garbling private memory.}
Foundational garbled RAM constructions~\cite{LO,GLO} established non-interactive private RAM execution, and tri-state circuits~\cite{HKO} supplied the connected small-memory primitives used here. Subsequent systems including EpiGRAM~\cite{Epi}, NanoGRAM~\cite{Nano}, PicoGRAM~\cite{Pico}, Garbled Merge~\cite{merge}, Zebra~\cite{Zebra}, and HSS-based garbled RAM~\cite{FHL} optimize per-access overhead under a spectrum of assumptions. Minimizing per-access cost and minimizing communication for packaging an arbitrary private database are distinct objectives. Our direct point of comparison is Concise Garbled RAM~\cite{GSY}, which explicitly charges initial private memory under one-way functions. We retain its first-read discipline, balanced routing, and connected garbling interfaces, eliminating its recursive position maps in Section~\ref{sec:reduce} and further sharpening its cache and leaf masking covers in Section~\ref{sec:sharp}.

\paragraph{Derivation of Table~\ref{tab:prior}.}
Write $\ell=\log m$ and $t=m+T$, fixing the word width $w=\Theta(\ell)$ before selecting an implementation. For $T\le m$, we have $t=\Theta(M/\ell)$ and $\log t=\Theta(\ell)$. Substituting $t$ instructions into the per-access bounds of prior schemes accounts for write-based loading of an arbitrary database:
\begin{itemize}
\item EpiGRAM~\cite{Epi} incurs $O(\lambda(w\ell^2+\ell^4))$ per access~\cite[Table~1]{Nano}, giving $O(M\lambda\ell^3)$.
\item NanoGRAM~\cite[Thm.~1.1]{Nano} improves the per-access factor to $O(\lambda(w\ell+\ell^3)\poly(\log\ell))$, giving $O(M\lambda\ell^2\poly(\log\ell))$.
\item Tri-state circuits~\cite{HKO} and Garbled Merge~\cite[Table~1]{merge} incur $O(t\lambda(w+\log^2 t)\log t)$ times $\log\log t$ and $\omega(1)$, respectively, yielding $O(M\lambda\ell^2\log\ell)$ and $O(M\lambda\ell^2)\cdot\omega(1)$.
\item PicoGRAM~\cite[Thm.~1.1]{Pico} achieves $O(\lambda(w\ell f(m)+\ell^3))$ per step for any arbitrarily slowly diverging $f$; setting $f(m)\le\ell$ gives $O(M\lambda\ell^2)$.
\end{itemize}
Any additional $\lambda$-bit input label per database bit is absorbed into these bounds. These upper bounds apply to write-based initialization and do not claim optimality for already-initialized stores. Here CCRH denotes circular correlation-robust hashing, and PicoGRAM additionally employs a random oracle (RO) for concrete optimizations.

\paragraph{Large-word and algebraic regimes.}
For $t$ instructions under decisional composite residuosity (DCR) and an RO, Zebra~\cite[Thms.~1.1--1.2]{Zebra} achieves $O(tw\log m)$ bits for bounded-integer arithmetic when $w\ge\lambda\log^2 m$ and $O(tw(\lambda+\log m))$ bits for Boolean RAM when $w\ge\lambda\log^\epsilon m$ for constant $\epsilon>0$; evaluating these formulas at the logarithmic words of Table~\ref{tab:prior} would omit padding costs. Under an $\mathrm{NC}^1$ PRF and circular-power assumptions (CP-DDH or CP-RLWE), Fickes, He, and Lin~\cite[Thm.~7.5, Cor.~7.6]{FHL} achieve $O(t(w+\lambda)\log m)+w^2\poly(\lambda)$ communication, where $\lambda$ measures group or ring element bit-length (as in PicoGRAM) rather than a 128-bit symmetric label.

\paragraph{Almost-independent permutations and hashing.}
Existing constructions of almost-independent permutations do not drop directly into our sparse regime. Take $T=\lambda$ and $m=T^3$ with domain size $U=\Theta(T^3)$: the error bound in Corollary~5.5 of Arbitman, Naor, and Segev~\cite{ANS} for $k=T$ is $T^2/\sqrt{U}+T^2/U$, whose first term grows as $\sqrt{T}$ and provides no starting contraction for standard amplification~\cite[Thm.~5.6]{ANS}, even though their construction achieves constant evaluation time on a word RAM in its intended regime. By contrast, Theorem~\ref{thm:mix} contracts a \emph{single differing target} before summing over prefix lengths, obtaining per-block failure $O(1/\sqrt{T})$ even at prefix length $T-1$.

Kaplan, Naor, and Reingold~\cite{KNR} study short-description almost-independent permutations, whereas our setting simultaneously exposes public coins $J$ in the joint view, charges garbling cost for every private probe, and forbids power-of-two domain rounding. Likewise, polynomial-size PRFs from OWF do not yield polylogarithmic Boolean circuits on an exact domain $[n]$. Our analysis combines single-point coupling of generalized Feistel networks~\cite{HR} and partial shuffles~\cite{HMR} with the bipartite-graph sum characterization of Pagh and Pagh~\cite{PP} (cf.\ cuckoo-hashing domain extension~\cite{BHKN}), bounding path connectivity to a distinguished edge under limited independence for public-coin projection mixing.

\paragraph{Concrete costs at finite parameters.}
Appendix~\ref{app:concrete} summarizes a concrete single-call read circuit that garbles a fresh table per lookup. For $T=4096$ steps on a $20$\,GiB database ($w=160$), layout traffic is $54.61$\,GiB versus $6.67$\,GiB for GSY's recursive masked arrays; on a $384$\,GiB database ($w=192$), layout traffic is $58.49$\,GiB versus $128.01$\,GiB for GSY, crossing over at $192$\,GiB. A local functional test of one address through all 30 blocks took roughly $400$ seconds. Since the finite circuit pays per-call table costs, it serves as a concrete diagnostic rather than an instantiation of Corollary~\ref{cor:main}.

\paragraph{Limitations and open questions.}
Our coefficient-one reduction relies on the connected fixed-route simulation of Lemma~\ref{lem:lbrom}, since Definition~\ref{def:layout} governs only the public routing transcript on private wires rather than the masked array or wire labels. Security holds for a single input fixed before public randomness and does not cover adaptive inputs, multi-execution persistence, or side-channel leakage.

Two theoretical questions remain open:
\begin{enumerate}
\item Can a static realization of $\Flay$ with $\poly(L)$ public bits achieve $O(1)$ private probes per image at $O(TL)$ private bits, removing the slowly diverging factor $g=\sqrt{\log(L+1)}$ from Theorem~\ref{thm:sparse} and the $(\log(L+1))^{3/2}$ factor from Theorem~\ref{thm:sharp}?
\item Section~\ref{sec:multi} shows that at low space redundancy ($r+w=o(M/T)$), single-execution privacy alone forces $\Omega(T\log(M/(T(r+w))))$ expected word reads and a worst-case read cap of $\Omega(M/(r+w))$, independently of any layout assumption, while Appendix~\ref{app:general} shows that polynomial preprocessing permits a single lookup when space is unconstrained. Whether analogous superlinear lower bounds extend from cell probes to communication complexity remains open.
\end{enumerate}

\bibliographystyle{splncs04}
\bibliography{references}

@misc{GSY,
 author={Vipul Goyal and Sagnik Saha and Yibin Yang},
 title={Concise Garbled {RAM}}, year={2026},
 howpublished={Cryptology ePrint Archive, Paper 2026/3133},
 url={https://eprint.iacr.org/2026/3133}}

@inproceedings{LO,
 author={Steve Lu and Rafail Ostrovsky}, title={How to Garble {RAM} Programs?},
 booktitle={Advances in Cryptology -- EUROCRYPT 2013}, year={2013},
 publisher={Springer}, address={Berlin, Germany}, pages={719--734}}

@inproceedings{GLO,
 author={Sanjam Garg and Steve Lu and Rafail Ostrovsky}, title={Black-Box Garbled {RAM}},
 booktitle={IEEE 56th Annual Symposium on Foundations of Computer Science (FOCS)}, year={2015},
 publisher={IEEE}, address={Los Alamitos, CA}, pages={210--229}, url={https://eprint.iacr.org/2015/307}}

@inproceedings{Epi,
 author={David Heath and Vladimir Kolesnikov and Rafail Ostrovsky},
 title={{EpiGRAM}: Practical Garbled {RAM}},
 booktitle={Advances in Cryptology -- EUROCRYPT 2022, Part I}, year={2022},
 publisher={Springer}, address={Cham, Switzerland}, pages={3--33},
 doi={10.1007/978-3-031-06944-4_1}}

@inproceedings{HKO,
 author={David Heath and Vladimir Kolesnikov and Rafail Ostrovsky},
 title={Tri-State Circuits: A Circuit Model That Captures {RAM}},
 booktitle={Advances in Cryptology -- CRYPTO 2023, Part IV},
 publisher={Springer}, address={Cham, Switzerland}, pages={128--160}, year={2023},
 doi={10.1007/978-3-031-38551-3_5},url={https://eprint.iacr.org/2023/455}}

@inproceedings{Nano,
 author={Andrew Park and Wei-Kai Lin and Elaine Shi},
 title={{NanoGRAM}: Garbled {RAM} with {$\widetilde{O}(\log N)$} Overhead},
 booktitle={Advances in Cryptology -- EUROCRYPT 2023, Part I}, year={2023},
 publisher={Springer},address={Cham, Switzerland},pages={456--486},
 doi={10.1007/978-3-031-30545-0_16},url={https://eprint.iacr.org/2022/191}}

@inproceedings{Pico,
 author={Tianyao Gu and Afonso Tinoco and Sri Harish G. Rajan and Elaine Shi},
 title={{PicoGRAM}: Practical Garbled {RAM} from Decisional {Diffie--Hellman}},
 booktitle={Advances in Cryptology -- CRYPTO 2025, Part VIII},year={2025},
 publisher={Springer}, address={Cham, Switzerland}, pages={247--281},
 doi={10.1007/978-3-032-01913-4_8},url={https://eprint.iacr.org/2025/1479},
 note={Full version, Cryptology ePrint 2025/1479}}

@inproceedings{merge,
 author={Can Liu and Lenny Liu and Ning Luo and David Heath},
 title={Improved Garbled {RAM} via Garbled Merge},
 booktitle={Proceedings of the 2026 ACM SIGSAC Conference on Computer and Communications Security (CCS)},
 publisher={ACM},address={New York, NY, USA},year={2026},
 url={https://eprint.iacr.org/2026/761}}

@inproceedings{Zebra,
 author={Tianyao Gu and Ashrujit Ghoshal and Elaine Shi},
 title={{Zebra}: Arithmetic Garbled {RAM} for Large Words from {DCR}},
 booktitle={Advances in Cryptology -- EUROCRYPT 2026, Part III},year={2026},
 publisher={Springer},address={Cham, Switzerland},pages={276--306},
 doi={10.1007/978-3-032-25324-8_10},
 url={https://eprint.iacr.org/2026/345},
 note={Full version, Cryptology ePrint 2026/345}}

@inproceedings{FHL,
 author={Chase Fickes and Jinye He and Wei-Kai Lin},
 title={A Low-Communication Garbled {RAM} from Homomorphic Secret Sharing},
 booktitle={Theory of Cryptography -- TCC 2026, Part I},year={2026},
 publisher={Springer},address={Cham, Switzerland},pages={310--343},
 doi={10.1007/978-3-032-43588-0_11},
 url={https://eprint.iacr.org/2026/1998},
 note={Full version, Cryptology ePrint 2026/1998}}

@inproceedings{HKN,
 author={David Heath and Vladimir Kolesnikov and Lucien K. L. Ng},
 title={Garbled Circuit Lookup Tables with Logarithmic Number of Ciphertexts},
 booktitle={Advances in Cryptology -- EUROCRYPT 2024, Part V}, year={2024},
 publisher={Springer}, address={Cham, Switzerland}, pages={185--215},
 doi={10.1007/978-3-031-58740-5_7},url={https://eprint.iacr.org/2024/369}}

@inproceedings{LLZ,
 author={Wei-Kai Lin and Zhenghao Lu and Hong-Sheng Zhou},
 title={Efficient Garbled Pseudorandom Functions and Lookup Tables from Minimal Assumption},
 booktitle={Theory of Cryptography -- TCC 2025, Part I}, year={2026},
 publisher={Springer}, address={Cham, Switzerland}, pages={64--96},
 doi={10.1007/978-3-032-12287-2_3},
 url={https://eprint.iacr.org/2025/578}}

@article{PP,
 author={Anna Pagh and Rasmus Pagh},
 title={Uniform Hashing in Constant Time and Optimal Space},
 journal={SIAM J. Comput.}, volume={38}, number={1}, year={2008},pages={85--96},
 doi={10.1137/060658400}}

@misc{BHKN,
 author={Itay Berman and Iftach Haitner and Ilan Komargodski and Moni Naor},
 title={Hardness-Preserving Reductions via Cuckoo Hashing},
 howpublished={arXiv:2105.01409}, year={2021},url={https://arxiv.org/abs/2105.01409}}

@misc{KNR,
 author={Eyal Kaplan and Moni Naor and Omer Reingold},
 title={Derandomized Constructions of {$k$}-Wise (Almost) Independent Permutations},
 howpublished={Electronic Colloquium on Computational Complexity, Report TR06-002},year={2006},
 url={https://www.wisdom.weizmann.ac.il/~naor/PAPERS/kwise.pdf}}

@misc{ANS,
 author={Yuriy Arbitman and Moni Naor and Gil Segev},
 title={Backyard Cuckoo Hashing: Constant Worst-Case Operations with a Succinct Representation},
 year={2010}, howpublished={Full version},
 url={https://www.wisdom.weizmann.ac.il/~naor/PAPERS/backyard_cuckoo_hashing.pdf}}

@misc{HR,
 author={Viet Tung Hoang and Phillip Rogaway},
 title={On Generalized {Feistel} Networks},
 howpublished={Full version of the CRYPTO 2010 paper}, year={2010},
 url={https://www.cs.ucdavis.edu/~rogaway/papers/feistel.pdf}}

@misc{HMR,
 author={Viet Tung Hoang and Ben Morris and Phillip Rogaway},
 title={An Enciphering Scheme Based on a Card Shuffle},year={2012},
 howpublished={arXiv:1208.1176},url={https://arxiv.org/abs/1208.1176}}

@misc{LN,
 author={Kasper Green Larsen and Jesper Buus Nielsen},
 title={Yes, There is an {ORAM} Lower Bound!},year={2018},
 howpublished={Cryptology ePrint Archive, Paper 2018/423},
 url={https://eprint.iacr.org/2018/423}}

@misc{BN,
 author={Elette Boyle and Moni Naor},
 title={Is There an Oblivious {RAM} Lower Bound?},year={2015},
 howpublished={Cryptology ePrint Archive, Paper 2015/863},
 url={https://eprint.iacr.org/2015/863}}

@article{PD,
 author={Mihai P{\u a}tra{\c s}cu and Erik D. Demaine},
 title={Logarithmic Lower Bounds in the Cell-Probe Model},
 journal={SIAM Journal on Computing},volume={35},number={4},year={2006},
 doi={10.1137/S0097539705447256}}

@inproceedings{LarsenPE,
 author={Kasper Green Larsen},
 title={Higher Cell Probe Lower Bounds for Evaluating Polynomials},
 booktitle={FOCS},publisher={IEEE},pages={293--301},
 year={2012},doi={10.1109/FOCS.2012.21}}

@article{GM,
 author={Anna G{\'a}l and Peter Bro Miltersen},
 title={The Cell Probe Complexity of Succinct Data Structures},
 journal={Theoretical Computer Science},year={2007},volume={379},
 number={3},pages={405--417},doi={10.1016/j.tcs.2007.02.047}}

@article{BKV,
 author={Elette Boyle and Ilan Komargodski and Neekon Vafa},
 title={Memory Checking Requires Logarithmic Overhead},
 journal={Journal of the ACM},volume={72},number={2},
 year={2025},doi={10.1145/3707202}}

@misc{GKW,
 author={Romain Gay and Iordanis Kerenidis and Hoeteck Wee},
 title={Communication Complexity of Conditional Disclosure of Secrets and Attribute-Based Encryption},
 howpublished={Cryptology ePrint Archive, Paper 2015/665},year={2015},
 url={https://eprint.iacr.org/2015/665}}

\clearpage
\appendix
\renewcommand{\theHsection}{app.\Alph{section}}
\renewcommand{\theHsubsection}{\theHsection.\arabic{subsection}}
\section{General Read Lower Bounds}\label{app:general}

An arbitrary single-execution garbled RAM in Section~\ref{sec:model} need not implement a static permutation or expose intermediate logical answers. Complementing Section~\ref{sec:multi}, we establish three layout-independent results under explicit probe conventions:
\begin{enumerate}
\item With unrestricted polynomial preprocessing, any short-input program admits a single-probe garbling via a precomputed truth table.
\item An explicit one-bit program forces $\Omega(\log m)$ expected initial-cell reads at constant space overhead and $(1-o(1))T$ reads near one copy of $M$, holding on every input without any online restriction.
\item For stateful evaluation, an information-transfer tradeoff across time cuts yields $\Omega(\log T)$ amortized probes whenever cross-cut simulation costs are bounded.
\end{enumerate}
None of these cell-probe bounds multiplies probes by $\lambda$ to infer communication lower bounds.

\subsection{Preprocessing Counterexample}

In the first two results, we count distinct initial cells of $(F,d)$ read before being overwritten during evaluation and decoding, treating reads of $X$, local computation, and auxiliary writes as free.

\begin{proposition}[Tabulating a complete program]\label{prop:tabulate}
Assume a PRF. Every program in Section~\ref{sec:model} with $\ell$ input bits and $r$ output bits admits a projective single-execution garbling with $2^\ell r$ table bits, $O(\ell\lambda)$ encoding bits, and a single $r$-bit table read. In particular, $\ell,r=O(w)$ yield polynomial setup time and $O(1)$ table probes at cell width $\Theta(w)$.
\end{proposition}
\begin{proof}
Sample a uniform shift $\tau\in\bits^\ell$ and independent PRF keys $K_{i,b}$ for $i\in[\ell],b\in\bits$. Set the label for input bit $b$ at position $i$ to $(\tau_i\xor b,K_{i,b})$. For each $a\in\bits^\ell$, let $x=a\xor\tau$ and store
\[
 F[a] = P^D(x)\xor\bigoplus_{i=0}^{\ell-1}\mathrm{PRF}_{K_{i,x_i}}(a)
\]
with $r$-bit PRF outputs and identity decoding. Given the selected labels, the evaluator reads row $a$ and cancels all $\ell$ pads. For privacy on a fixed input $x$, replacing each unselected key's PRF by an independent random function makes every row $a'\ne a$ independently uniform conditioned on the active labels and row $a$. The simulator samples a uniform active row $a$ and active keys, fills $F[a]$ from $P^D(x)$, and fills all other rows uniformly. Since $w=O(\log m)$ and $m=\poly(\lambda)$, enumerating $2^\ell$ inputs runs in polynomial time.
\qed\end{proof}

Proposition~\ref{prop:tabulate} rules out an unrestricted probe lower bound on $(F,d)$: at $m=2^\ell$ and $r=w$, the table occupies exactly $M$ bits and requires only one table probe, at the expense of up to $2^\ell$ setup executions or exponential space for wider inputs.

\subsection{Whole-Evaluation Cell Sampling}

Adapting cell sampling for polynomial evaluation~\cite{GM,LarsenPE}, we design a $T$-step one-bit program whose coefficients follow a random affine progression, ensuring that a small drop in linear rank affects many queries while allowing full linear equations to be recovered from one-bit equality tests.

\paragraph{Program.}
Set $k=T-1$, identify words with $\mathbb{K}=\F_{2^w}$, write $[b]_m$ for the integer representation of $b\in\mathbb{K}$ reduced modulo $m$, and let $i_j\in\mathbb{K}$ represent $j$. On input $(u,v,a,z,o)\in\mathbb{K}^4\times\bits$, compute
\[
 f_D(u,v,a) = \sum_{j=0}^{k-1} a^j D\big[[u i_j+v]_m\big]
\]
by reverse Horner evaluation in $k$ reads plus one final step, returning $o$ if $f_D(u,v,a)=z$ and $1-o$ otherwise (padded to one word). A polynomial basis and binary long division require $O(w^2)$ gates per step and $O(1)$ registers.

\begin{theorem}[Cell sampling]\label{thm:whole}
Consider any garbling of the program above satisfying Section~\ref{sec:model}. Let $(F,d)$ occupy $S$ cells of $B$ bits ($C=SB$) and let $e$ occupy $E$ bits, including all padding and database-dependent advice. Let $P_0$ count the distinct initial cells of $(F,d)$ read during evaluation and decoding. For integers $0\le s<S$ and $1\le g\le m$, set
\[
 \delta=\frac{g}{m},\qquad
 \alpha=\frac{m\lfloor 2^w/m\rfloor}{2^w},\qquad
 \nu=2^{E+sB-(m-g+1)w},
\]
\[
 \pi=\frac{k\alpha\delta}{1+(k-1)\alpha\delta}\left(1-\frac{k-1}{2^w}\right).
\]
Then for every fixed database and input,
\begin{align}
 \mathbb{E}P_0 &\ge \frac{S}{S-s}(\pi-\nu) - \negl(\lambda),\label{eq:linearprobe}\\
 \Pr[P_0\le h] &\le (1-\pi+\nu)\frac{\binom{S}{h}}{\binom{s}{h}} + \negl(\lambda)
 \qquad(0\le h\le s).\label{eq:tailprobe}
\end{align}
\end{theorem}
\begin{proof}
Let $b_j$ be the $j$-th unit vector and $V=\sum_{j=0}^{k-1}a^j b_{[u i_j+v]_m}\in\mathbb{K}^m$. For uniform $(u,v,a)$ and any fixed subspace $W\subseteq\mathbb{K}^m$ of dimension at most $m-g$, mark $g$ coordinate vectors outside $W$. The $k$ affine values $ui_j+v$ are pairwise independent and uniform before reduction, and remain pairwise independent after reduction modulo $m$, hitting the marked set with probability $p\ge\alpha\delta$ per visit. Letting $Z$ count marked visits, $\mathbb{E}Z=kp$ and $\mathbb{E}Z^2=kp+k(k-1)p^2$, so Cauchy--Schwarz gives $\Pr[Z>0]\ge kp/(1+(k-1)p)\ge k\alpha\delta/(1+(k-1)\alpha\delta)$. Given a marked visit, the vector polynomial modulo $W$ has a nonzero coefficient; applying a linear functional preserving it yields a nonzero scalar polynomial in $a$ of degree at most $k-1$, which avoids roots with probability at least $1-(k-1)2^{-w}$. Hence $\Pr[V\notin W]\ge\pi$.

\paragraph{Replay on a cell sample.}
Fix output bit $o\in\bits$, draw a uniform database $D$, garble once, and sample an independent uniform $s$-subset $J\subseteq[S]$ together with independent replay tapes for every $(u,v,a,z)$. Since $2^{4w}=\poly(\lambda)$, all $2^{4w}$ full executions on fresh copies are simultaneously correct except with negligible probability. Call $z=f_D(u,v,a)$ the true trial for $(u,v,a)$, and let $p_J$ be the fraction of triples $(u,v,a)$ whose true trial reads only initial cells in $J$. Given $e$, $J$, the initial cell contents at $J$, and the replay tapes, an unbounded decoder enumerates all $z\in\mathbb{K}$, computes $X=\mathsf{En}(e,(u,v,a,z,o))$, and replays evaluation, aborting only upon requesting an initial cell outside $J$. Under simultaneous correctness, every completed replay returning $o$ must correspond to the true $z$, revealing the linear equation $V\cdot D=z$ for every covered triple.

\paragraph{Counting and privacy transfer.}
Whenever $p_J>1-\pi$, the covered query vectors span dimension at least $m-g+1$ by the subspace bound, so the $E+sB$ bits available to the decoder leave at most $2^{(g-1)w}$ consistent databases. Counting over uniform $D$ gives $\Pr[p_J>1-\pi]\le\nu+\negl(\lambda)$ and $\mathbb{E}p_J\le 1-\pi+\nu+\negl(\lambda)$. For any true trial making $p$ distinct probes, its coverage probability over $J$ is $\binom{s}{p}/\binom{S}{p}\ge 1-p(S-s)/S$, proving~\eqref{eq:linearprobe} and~\eqref{eq:tailprobe} on random true trials. Finally, an efficient observer given $(F,X,d)$ can run evaluation with fresh coins to test $P_0\le h$ or accept with probability $P_0/2^{\ceil{\log S}}$; single-execution privacy transfers both bounds to every fixed instance with output $o$ up to negligible advantage, and repeating for $o\in\{0,1\}$ completes the proof.
\qed\end{proof}

\begin{corollary}[Space-probe tradeoff]\label{cor:whole}
Assume $B=\Theta(w)$, $E\le M/4$, and $C=O(M)$, and put $\rho=((C-M)_++E+B)/M$. On every instance of the program above,
\[
 \mathbb{E}P_0 = \Omega\!\left(\frac{\log(1+T\rho)}{\rho}\right).
\]
In particular, constant space overhead forces $\Omega(\log T)=\Omega(\log m)$ expected reads, $\rho=O(1/T)$ forces $\Omega(T)$, and $\rho=o(1/T)$ forces $\mathbb{E}P_0\ge(1-o(1))T$.
\end{corollary}
\begin{proof}
Simultaneous correctness across all $a=0$ queries forces $C+E\ge M$ for sufficiently large parameters. Set $s=\lfloor((m-g)w-E)/B\rfloor$ with $1\le g\le m/2$, giving $s=\Theta(m)$, $\nu\le 2^{-w}$, and $(S-s)/S\le(M/C)(\delta+\rho)$. When $k\rho=O(1)$, choosing $g=\ceil{m/k}$ gives $\pi=\Omega(1)$ and $\mathbb{E}P_0=\Omega(k)$; when $k\rho=o(1)$, choosing $g=\ceil{m\sqrt{\rho/k}}$ makes $\rho=o(\delta)$ and $k\delta=o(1)$, yielding $(1-o(1))k$ via~\eqref{eq:linearprobe}. When $k\rho$ exceeds a large constant, choosing $g=\min(\lfloor m/2\rfloor,\ceil{m\rho})$ yields $1-\pi+\nu=O(1/(k\rho))$ and $\binom{S}{h}/\binom{s}{h}\le\exp(O(h\rho))$ for $h\le s/2$; taking $h=\lfloor c\log(1+k\rho)/\rho\rfloor$ for small $c>0$ forces $\Pr[P_0\le h]<1/2$ by~\eqref{eq:tailprobe}. Finally, $\log T=\Theta(\log m)$ since $\lambda\le T\le m\le\poly(\lambda)$.
\qed\end{proof}

\subsection{Stateful Time-Cut Tradeoff}

To obtain a multiplicative factor of $T$, we adapt binary-tree information transfer~\cite{PD,LN} while explicitly tracking offline preprocessing via a two-party cut experiment (cf.\ online versus offline ORAM~\cite{BN}). Throughout this subsection only, let $n=T/4$ be a power of two (distinct from the padded physical domain size elsewhere in the paper), with $T=4n\ge\lambda$ and $m\ge 4n$.

\paragraph{Program and trace.}
The database stores $n$ two-word records followed by $n$ initially zero scratch words. Each record specifies an operation, a scratch address, and a $w$-bit payload: a write stores the payload, a read adds the binary inner product of the read word and payload modulo $2$ to a one-bit accumulator, and a no-op leaves state unchanged. Each slot takes four steps (two to read the record, one for the scratch operation, one to update the accumulator), ignoring the external input and outputting only the final accumulator padded to one word.

Track a shared memory of $A$-bit addresses and $B$-bit cells, letting $Q$ count total reads and writes to it. Partition the evaluation and decoding trace into $n$ consecutive slots using any fixed public polynomial-time rule on the view and evaluator coins. For an internal node $v$ of the complete binary tree over the $n$ slots with half-size $\ell$, put $N_v=\ell w$, let $L_v,R_v$ be the sets of distinct addresses touched in its left and right halves, and set $k_v=|L_v\cap R_v|$ and $q_v$ to the total probes in both halves.

\paragraph{Two-party cut simulation.}
For node $v$, set the left-half records to write the $\ell$ words of $s\in\bits^{N_v}$ into scratch locations $0,\ldots,\ell-1$, set the right-half records to read those locations with payloads $t\in\bits^{N_v}$, and make all other records no-ops; the program outputs $\langle s,t\rangle_2$. Fix all independent random tapes as shared randomness, giving $s$ to Alice and $t$ to Bob. A triple $(a_v,c_v,r_v)$ is \emph{feasible} if, for every tape fixing: (1) Alice and Bob run a deterministic $a_v$-bit protocol whose leaves fix the shared memory contents immediately before the left half; (2) Alice reproduces the left probes and updates from $s$ and the leaf, sending a fixed-length $c_v$-bit state to Bob; and (3) Bob reproduces the right probes and updates from $t$, the leaf, the state, and the updated shared memory, then recovers the final answer with at most $r_v$ additional reads from that memory (with error at most $\epsilon$ over tapes per input pair).

\begin{theorem}[Time-cut probe tradeoff]\label{thm:cut}
Let a single-execution garbled RAM for this program satisfy Section~\ref{sec:model} with negligible $\epsilon$. Set $D_*=A+B$, $\Gamma_v=a_v+c_v+(D_*+1)r_v$, and $\mathcal{V}=\{v:\Gamma_v\le N_v/8\}$. For any feasible parameters and every fixed instance,
\begin{align*}
 32(\log n+D_*)\mathbb{E}Q &\ge (1-o(1))\sum_{v\in\mathcal{V}} N_v,\\
 32(\log n+D_*)\mathbb{E}Q + 8\sum_v \Gamma_v &\ge (1-o(1))\frac{nw\log n}{2}.
\end{align*}
Whenever $A+B=O(w)$ and $\Omega(\log n)$ full levels lie in $\mathcal{V}$, expected amortized probe complexity is $\Omega(\log T)$ per logical step.
\end{theorem}
\begin{proof}
Fix $v\in\mathcal{V}$ and abbreviate $N=N_v$, $a=a_v$, $c=c_v$, $r=r_v$, $b=\lfloor N/32\rfloor$, and $K=\lfloor N/(32D_*)\rfloor$. Let $\mathcal{E}=\{|L_v|\le b,\ |R_v|\le b,\ k_v\le K\}$. Fix the shared tapes and let $h(s,t)$ denote Bob's recovered bit. We decompose $\mathbf{1}_{\mathcal{E}}(-1)^{h(s,t)}$ as a sum of expectations of product functions $f(s)g(t)$.

Guess the protocol leaf, the $c$-bit state, and a sorted set $H$ of at most $K+r$ addresses together with their post-left contents (intending $H=L_v\cap R^+$ where $R^+=R_v\cup\{\text{Bob's extra read addresses}\}$). At most $2^{a+c+1+D_*(K+r)}$ guesses exist. Alice verifies her rectangle of the leaf, the state, $|L_v|\le b$, $H\subseteq L_v$, and the contents of $H$. Bob overwrites the leaf's pre-left memory at $H$ with the guessed contents, simulates the right half and recovery, and verifies his rectangle, $|R_v|\le b$, $H\subseteq R^+$, and $|H\cap R_v|\le K$. Independently color every address red or blue with probability $1/2$: Alice requires $L_v\setminus H$ to be all red and sets $f(s)=2^{|L_v\setminus H|}$; Bob requires $R^+\setminus H$ to be all blue and sets $g(t)=(-1)^{\widehat{h}}2^{|R^+\setminus H|}$ (zero on any failed check).

Coloring eliminates all unreported intersections: for any surviving pair, Bob's simulated reads outside $H$ see exact pre-left or Bob-written values, so induction reproduces the exact right trace and forces $H=L_v\cap R^+$. Exactly one guess survives on $\mathcal{E}$ (none outside), and averaging over colors cancels the powers of two. Since the inner-product matrix $((-1)^{\langle s,t\rangle_2})_{s,t}$ has orthogonal rows of squared norm $2^N$, each guess and coloring satisfies $|\mathbb{E}_{s,t}(-1)^{\langle s,t\rangle_2}f(s)g(t)|\le 2^{-N/2+2b+r}$. Summing over all guesses bounds the correlation by $2^{1+\Gamma_v+D_*K+2b-N/2}\le 2^{1-9N/32}$, giving $\Pr[\mathcal{E}]\le 2\epsilon+2^{1-9N/32}$.

Each inner-product output has probability at least $1/4$, and $\mathcal{E}$ is efficiently testable from $(F,X,d)$ with fresh coins. Single-execution privacy transfers $\Pr[\mathcal{E}]=o(1)$ uniformly across all nodes $v$ to every fixed instance. Outside $\mathcal{E}$, $N_v\le 32(q_v+D_*k_v)$; since every trace satisfies $\sum_v q_v=Q\log n$ and $\sum_v k_v\le Q$ (mapping each crossing to its unique least common ancestor), summing expectations over $\mathcal{V}$ and using $N_v<8\Gamma_v$ for $v\notin\mathcal{V}$ proves both inequalities.
\qed\end{proof}

\paragraph{Scope and numerical illustration.}
Theorem~\ref{thm:cut} yields $\Omega(\log T)$ amortized probes for streaming or sublinear-window implementations ($\Gamma_v=O(n^{1-\xi}w)$), whereas an unrestricted offline garbler can precompute the single-bit answer since this program ignores external input. Table~\ref{tab:probe-scope} summarizes the resource assumptions across Appendix~\ref{app:general}. As a numerical illustration of~\eqref{eq:linearprobe}, taking $m=2^{30}$, $T=4096$, $B=w=160$, $C=M$, $E=2^{17}$, and $g=14{,}665$ gives $s=1{,}073{,}726{,}339$ and $\lfloor S(\pi-\nu)/(S-s)\rfloor=3672$ (a theoretical lower-bound term unrelated to the concrete prototype in Appendix~\ref{app:concrete}). Section~\ref{sec:multi} removes the simulation hypothesis of Theorem~\ref{thm:cut} to obtain superlinear expected reads at low redundancy from single-execution privacy alone.

\begin{table}[tbp]
\centering
\caption{Layout-independent probe bounds and their resource conditions. All lower bounds hold in expectation; the final row requires bounded cut simulation on $\Omega(\log T)$ levels.}
\label{tab:probe-scope}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Resource condition & Probes counted\\
\midrule
Prop.~\ref{prop:tabulate} & Polynomial space, short input & One table lookup suffices\\
Cor.~\ref{cor:whole} & Constant space factor, short $e$ & $\Omega(\log T)$ initial cells per run\\
Cor.~\ref{cor:whole} & $\rho=o(1/T)$ & $(1-o(1))T$ initial cells per run\\
Thm.~\ref{thm:cut} & Small $\Gamma_v$, $A+B=O(w)$ & $\Omega(T\log T)$ shared probes per run\\
\bottomrule
\end{tabular}
\end{table}

\section{Concrete Finite-Size Tradeoffs}\label{app:concrete}

The asymptotic proofs in Sections~\ref{sec:reduce}--\ref{sec:sharp} use tri-state private memories for the small shift tables. To inspect concrete finite-parameter tradeoffs between our bipartite-graph layout and GSY's recursive position maps, we price a standalone single-call lookup circuit that transmits a freshly masked table per read, and summarize the resulting crossover with GSY, explicit-map compression margins, and artifact verification. Since this circuit pays linearly in table size per call, it is a concrete diagnostic rather than an instantiation of Corollary~\ref{cor:main}.

\subsection{Single-Call Lookup Circuit}

Adapting the one-hot and split-mask methods of Heath, Kolesnikov, and Ng~\cite{HKN} and Lin, Lu, and Zhou~\cite{LLZ}, let $f\colon\bits^c\to\bits^h$ be a fixed secret table known to the garbler. Each call draws independent internal coins and outputs fresh ordinary wire labels (with no global Free-XOR assumption).

Bridge the $c$ input wires to fresh ordinary label pairs with local zero-label colors $\alpha$, so the evaluator holds local labels of colors $z=x\xor\alpha$. Independently per output bit $j\in[h]$, expand a depth-$c$ PRG seed tree into leaves $A^j_r$, sample an offset $\Delta_j$ with color bit $1$, and deliver sibling subtree XORs under local input keys together with $\Delta_j\xor\bigoplus_r A^j_r$, yielding the one-hot vector $E^j_r=A^j_r\xor[r=z]\Delta_j$. Sample independent PRF keys $K_{i,b}$ and a uniform mask $\tau\in\bits^h$, set $g_{i,b}(r)=[r_i=b]F_{K_{i,b}}(r)$, and publish the masked column array
\[
 C[r] = f(r\xor\alpha)\xor\tau\xor\bigoplus_{i=0}^{c-1} g_{i,r_i}(r).
\]
Writing $\pair{d,A}=\bigoplus_{r:d(r)=1}A_r$ and $B_{i,b,j}=\pair{g_{i,b,j},A^j}$, sample label-length pads $Z_{i,j}$ and deliver $(K_{i,b},(Z_{i,j}\xor B_{i,1-b,j})_{j=0}^{h-1})$ under local key $(i,b)$. The evaluator aggregates
\[
 V_j = \pair{C_j,E^j}\xor\bigoplus_{i=0}^{c-1}(Z_{i,j}\xor B_{i,1-z_i,j})\xor\bigoplus_{i=0}^{c-1}\pair{g_{i,z_i,j},E^j},
\]
while the garbler computes $U_j=\pair{C_j,A^j}\xor\tau_j\Delta_j\xor\bigoplus_i(Z_{i,j}\xor B_{i,0,j}\xor B_{i,1,j})$ and translates only the single aggregated pair $(U_j,U_j\xor\Delta_j)$ into fresh ordinary output labels (avoiding the multi-key offset correlation noted in Remark~2.1 of~\cite{LLZ}).

\begin{proposition}[Single-call lookup communication]\label{prop:rom}
In the fixed-trace garbling model, one active hidden lookup with fresh ordinary boundary labels requires
\begin{equation}\label{eq:rom}
 \mathcal{B}(c,h) = 2^c h + \lambda\big((4c+3)h + 4c\big)
\end{equation}
bits, and independent calls compose sequentially in causal order.
\end{proposition}
\begin{proof}
Erase unavailable bridge rows and inactive deliveries using unique PRF tags, reparameterize active deliveries by $L_{i,j}=Z_{i,j}\xor B_{i,1-z_i,j}$, and replace the PRFs under inactive keys $K_{i,1-z_i}$ by random functions so that all rows $r\ne z$ of $C$ become uniform (while $\tau$ masks row $z$). Replacing PRG expansions along the missing seed-tree path by random children makes $E^j$ and $V_j$ independent of $\Delta_j$, allowing the inactive exit translation row to be randomized while programming the active row to the live output label. Summing $2c$ bridge labels, $(2c+1)h$ one-hot labels, $2c(h+1)$ delivery labels, $2h$ output translations, and $2^ch$ bits for $C$ gives~\eqref{eq:rom}.
\qed\end{proof}

\subsection{Finite Crossover with GSY}

We evaluate $T=4096$ steps at $\lambda=128$-bit labels, capping rectangle padding at $20$\,MiB and private reads at $243$ per step (matching the 27-block, three-table linear isolation baseline of Section~\ref{sec:isolate}), certifying block count $R$ by exact integer arithmetic on~\eqref{eq:bound} at projection distance $2^{-130}$. Each binary gate (including XOR) is charged four label lengths; finite-field bases of degrees $r=20,21,24,25$ use irreducible polynomials $X^r+f(X)$ with $f$ encoded low-order-first as $9,5,27,9$.

\begin{table}[tbp]
\caption{Internal layout comparison for $T=4096$ steps on a $20$\,GiB database ($m=2^{30},w=160$). Private state is in MiB; ROM lookups, gate rows, and totals are in GiB. A dash in $p$ marks the linear isolation baseline.}
\label{tab:frontier}
\centering
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Design & $d_*$ & Bits & $p$ & $R$ & Reads & State & ROM & Gates & Total\\
\midrule
Isolation &2&$15,15,15$&---&27&243&9.809&49.780&10.118&59.898\\
Min. traffic &2&$14,15$&4&26&156&4.723&25.445&28.603&54.047\\
Selected &2&$14,14$&4&30&180&3.633&21.844&32.769&54.613\\
Graph &2&$13,14$&6&27&162&2.452&16.166&49.959&66.126\\
Min. state &3&$12,13$&26&22&176&0.999&8.946&349.325&358.271\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:frontier} shows that our selected configuration ($a=20$, $b=1025$, two 10-bit chunks, $R=30$, $\log_2\delta\le -133.23$) cuts private state by $63.0\%$ and layout traffic by $8.8\%$ relative to linear isolation. Table~\ref{tab:gsy} and Figure~\ref{fig:map} sweep database sizes at $w=192$ (holding the shared top-level array $A$, CPU, cache, and top-level ROM identical across both schemes). Our layout crosses below GSY's four-image recursive map payload~\cite[Eq.~(10)]{GSY} at $192$\,GiB ($57.197$ vs.\ $64.009$\,GiB). At $384$\,GiB ($m=2^{34}$), our layout costs $58.492$\,GiB versus $128.009$\,GiB for GSY four-image packing, $92.087$\,GiB for denser $\lfloor w/\ceil{\log(m_i+T)}\rfloor$-field packing, and $70.004$\,GiB for the first fixed-width map alone—and even beats the $\log((m+T)!)>65.114$\,GiB lossless-compression lower bound for an arbitrary uniform permutation on $m+T$ elements (by over $6.598$\,GiB even after charging $(n-m-T)w$ extra padding). Panel~(b) of Table~\ref{tab:gsy} compares only the hidden lookups at $c=14,\kappa=128$: Eq.~\eqref{eq:rom} ($21.844$\,GiB) sits $7.0\%$ below LLZ~\cite[Remark~4.6]{LLZ} and $34.3\%$ above Logrow~\cite[Thm.~1]{HKN} (which uses CCRH and Free-XOR).

\begin{table}[tbp]
\caption{Communication estimates in GiB for $T=4096$ steps across database sizes. Panel~(a) compares the shared masked array plus position representation; Panel~(b) isolates only the hidden lookups inside our layout at 128-bit key length.}
\label{tab:gsy}
\centering
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
Database (GiB) & 20 & 24 & 96 & 192 & 384 & 768\\
Word (bits) & 160 & 192 & 192 & 192 & 192 & 192\\
\midrule
\multicolumn{7}{@{}l}{\emph{(a) Delivery of the array and representation of positions}}\\
Shared array $A$ &20.020&24.023&96.023&192.023&384.023&768.023\\
GSY maps $P$~\cite{GSY} &6.674&8.009&32.009&64.009&128.009&256.009\\
Our layout $G$ &54.613&54.613&55.785&57.197&58.492&62.147\\
GSY~\cite{GSY}, $A+P$ &26.693&32.032&128.032&256.032&512.032&1024.032\\
Ours, $A+G$ &74.633&78.636&151.808&249.220&442.516&830.171\\
$P-G$ &$-47.939$&$-46.604$&$-23.776$&$+6.812$&$+69.517$&$+193.861$\\
\midrule
\multicolumn{7}{@{}l}{\emph{(b) Identical hidden lookups at 128-bit key length}}\\
Logrow~\cite[Thm.~1]{HKN} &16.263&16.263&16.150&16.041&16.509&16.977\\
LLZ~\cite[Thm.~1.1]{LLZ} &23.501&23.501&23.349&23.198&23.880&24.562\\
Ours, Eq.~\eqref{eq:rom} &21.844&21.844&21.667&21.509&22.125&22.742\\
\bottomrule
\end{tabular*}
\end{table}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1.27cm,y=.52cm,every node/.style={font=\small}]
\foreach \level/\txt in {2/4,4/16,6/64,8/256,10/1024}{
 \draw[black!20] (0,\level)--(7,\level);
 \node[anchor=east] at (-.05,\level){\txt};
}
\draw[->] (0,1.45)--(0,10.8) node[above]{GiB};
\draw (0,1.45)--(7.2,1.45);
\foreach \xx/\vv in {0/24,1/48,2/96,3/192,4/384,5/768,6/1536,7/3072}{
 \draw (\xx,1.45)--(\xx,1.32);
 \node[anchor=north] at (\xx,1.26){\vv};
}
\node at (3.5,.15) {Raw database size (GiB)};
\draw[black!65,densely dotted] (4,1.45)--(4,10.4);
\draw[black!80,dashed,thick] plot[mark=square,mark size=1.5pt] coordinates {(0,3.0016) (1,4.0008) (2,5.0004) (3,6.0002) (4,7.0001) (5,8.0000) (6,9.0000) (7,10.0000)};
\draw[orange!80!black,thick] plot[mark=triangle*,mark size=1.5pt] coordinates {(0,1.9556) (1,3.0007) (2,4.0447) (3,5.0876) (4,6.1294) (5,7.1700) (6,8.2095) (7,9.2479)};
\draw[teal!75!black,thick] plot[mark=*,mark size=1.5pt] coordinates {(0,5.7712) (1,5.7327) (2,5.8018) (3,5.8379) (4,5.8702) (5,5.9576) (6,6.0207) (7,6.0435)};
\draw[teal!75!black,thick] (0.1,-.75)--(.8,-.75) node[midway] {$\bullet$};
\node[anchor=west] at (.9,-.75){Our layout};
\draw[black!80,dashed,thick] (3.8,-.75)--(4.5,-.75);
\node[anchor=west] at (4.6,-.75){GSY maps~\cite{GSY}};
\draw[orange!80!black,thick] (.1,-1.5)--(.8,-1.5);
\node[anchor=west] at (.9,-1.5){First map, fixed-width fields};
\end{tikzpicture}
\caption{Position representation costs for $T=4096$, $w=192$ on logarithmic axes. The dashed curve reconstructs GSY's four-image recursion~\cite[Eq.~(10)]{GSY} (payloads only), and the orange curve shows a fixed-width first-level map; our layout curve includes hidden reads, gate rows, and public descriptions.}
\label{fig:map}
\end{figure}

\subsection{Functional Verification}

A single-process Node.js 24.8.0 prototype (HMAC-SHA-256, 16-byte labels) executed one address through all 30 selected blocks, matching plaintext on all 930 boundary bits across 180 lookups, 42,000 ANDs, and 92,220 XORs ($14{,}316{,}480$ bytes per address; $399.8$\,s on a Ryzen 5 5600 due to $>4.1\times 10^7$ mask evaluations). Exhaustive checks verified all 1,732 $2\times 2$ bipartite graphs over $\mathbb{Z}_4$ (matching Lemma~\ref{lem:free}), all $157{,}464$ four-step read/write traces on 3-word databases (matching Lemma~\ref{lem:names}), and a negative example with three linearly dependent common keys $a,b,a\xor b$ on $8$-vertex sides where direct linear hashing yields connection probability $0.118164$, violating the $p=4$ bound $0.073242$ (vs.\ $0.047268$ for independent hashing).

All integer certificates, frontier sweeps, sampler bounds, and finite lower-bound checks are reproducible via the synthetic Node.js verification scripts (\path{graph-cost.mjs}, \path{graph-search.mjs}, \path{baselines.mjs}, \path{word-probes.mjs}, \path{bounds.mjs}, \path{access-check.mjs}, and \path{multiscale-check.mjs}).

\end{document}